\documentclass[a4paper,11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage[margin=23mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,needspace,enumitem,etoolbox}
\usepackage[table]{xcolor}
\usepackage{float,pict2e}
\usepackage[title,titletoc]{appendix}
\usepackage[hidelinks,linktoc=page,bookmarksnumbered]{hyperref}
\usepackage{bookmark}
\makeatletter
\patchcmd{\@maketitle}{\null\vskip 2em}{}{}{}
\patchcmd{\@maketitle}{\vskip 1.5em}{\vskip .9em}{}{}
\patchcmd{\@maketitle}{\vskip 1em}{\vskip 0pt}{}{}
\patchcmd{\l@section}{\addvspace{1.0em \@plus\p@}}{\addvspace{3.5pt}}{}{}
\makeatother
\setlist[enumerate]{topsep=4pt,itemsep=2pt,parsep=0pt,leftmargin=*,label=\textup{(\roman*)}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\numberwithin{equation}{section}
\newcommand{\E}{\mathbb E}
\newcommand{\R}{\mathbb R}
\newcommand{\Fq}{\mathbb F_q}
\newcommand{\one}{\mathbf 1}
\newcommand{\J}{\mathbf J}
\newcommand{\Id}{\mathbf I}
\newcommand{\cH}{\mathcal H}
\newcommand{\cS}{\mathcal S}
\newcommand{\cT}{\mathcal T}
\newcommand{\cL}{\mathcal L}
\newcommand{\cA}{\mathcal A}
\newcommand{\cB}{\mathcal B}
\newcommand{\M}{\mathbf M}
\newcommand{\D}{\mathbf D}
\newcommand{\bP}{\mathbf P}
\newcommand{\K}{\mathbf K}
\newcommand{\bx}{\mathbf x}
\newcommand{\by}{\mathbf y}
\newcommand{\F}{\mathsf F}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\op}{\mathrm{op}}
\newcommand{\frob}{\mathrm F}
\newcommand{\BPP}{\mathsf{BPP}_0}
\newcommand{\UPP}{\mathsf{UPP}_0}
\newcommand{\PRP}{\mathsf P^{\mathsf{RP}}}
\newcommand{\pub}{\mathsf R_{\mathrm{pub}}}
\newcommand{\priv}{\mathsf U_{\mathrm{priv}}}
\DeclareMathOperator{\sr}{sr}
\DeclareMathOperator{\mc}{mc}
\DeclareMathOperator{\rect}{rect}
\DeclareMathOperator{\wrect}{wrect}
\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\sgn}{sgn}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\tr}{tr}

\newcommand{\proofloc}[2]{\par\nobreak\noindent
  The proof is in \hyperref[#1]{Section~\ref*{#2}}.\par}
\newcommand{\apploc}[2]{\par\nobreak\noindent
  The proof is in \hyperref[#1]{Appendix~\ref*{#2}}.\par}
\newcommand{\hereproof}[1]{\par\nobreak\noindent
  The \hyperref[#1]{proof} follows below.\par}
\newcommand{\proofanchor}[1]{\phantomsection\label{#1}}
\newcommand{\proofstart}[2]{\par\Needspace{6\baselineskip}\proofanchor{#2}\begin{proof}[Proof of #1]}

\newcommand{\PNP}{\mathsf P^{\mathsf{NP}}}
\newcommand{\DN}{\mathsf D^{\mathsf{NP}}}
\newcommand{\Rects}{\mathsf{Rect}}
\newcommand{\FF}{\mathbb F_2}
\newcommand{\KK}{\mathbb K}
\newcommand{\cE}{\mathcal E}
\newcommand{\cN}{\mathcal N}
\newcommand{\cV}{\mathcal V}
\newcommand{\cU}{\mathcal U}
\newcommand{\cW}{\mathcal W}
\newcommand{\cY}{\mathcal Y}
\newcommand{\cC}{\mathcal C}
\newcommand{\cD}{\mathcal D}
\newcommand{\cP}{\mathcal P}
\newcommand{\cI}{\mathcal I}
\newcommand{\cR}{\mathcal R}
\newcommand{\pp}{\mathsf P}
\newcommand{\pq}{\mathsf Q}
\newcommand{\fc}{\mathsf c}
\newcommand{\fl}{\mathsf L}
\newcommand{\fy}{\mathsf Y}
\newcommand{\fq}{\mathsf G}
\newcommand{\ff}{\mathsf f}
\newcommand{\bz}{\mathbf z}
\newcommand{\bu}{\mathbf u}
\newcommand{\bv}{\mathbf v}
\newcommand{\bw}{\mathbf w}
\newcommand{\bB}{\mathbf B}
\newcommand{\bA}{\mathbf A}

\newcommand{\bU}{\mathbf U}

\newcommand{\be}{\mathbf e}
\newcommand{\bits}{\{0,1\}}
\newcommand{\trans}{\mathsf T}
\newcommand{\lin}{\operatorname{span}}
\newcommand{\sym}{\operatorname{Sym}}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\ord}{\operatorname{ord}}

\newcommand{\ordlog}{\operatorname{ord}_2}

\title{Constant Margin, Small Monochromatic Rectangles,\\and Polynomial Sign-Rank}
\author{Haoyu Wang\\
  \normalsize Penn State University\\
  \small\texttt{hjw5492@psu.edu}
  \and
  Pei Wu\\
  \normalsize Penn State University\\
  \small\texttt{pei.wu@psu.edu}}
\date{}
\hypersetup{pdftitle={Constant Margin, Small Monochromatic Rectangles, and Polynomial Sign-Rank},pdfauthor={Haoyu Wang and Pei Wu}}
\begin{document}
\maketitle
\begin{abstract}
For every sufficiently large $n$, we construct a symmetric
$2^n\times 2^n$ sign matrix of constant margin complexity whose
largest monochromatic rectangle has relative area
$2^{-\Theta(n^{1/10})}$. Its sign-rank is $\Omega(n^{3/5})$.
The associated total Boolean function separates $\BPP$ from
$\Rects$ and hence from $\PNP$, $\PRP$ and $\UPP$ in communication
complexity. It has a constant-cost one-way public-coin protocol
with error at most $1/3$, whereas private-coin protocols need
$\Theta(\log n)$ bits even with arbitrary interaction and any
positive advantage over guessing. We also obtain unbounded
sign-rank at a single fixed value of margin complexity. \footnote{\textbf{Note of this version.} This is a preliminary version, prepared by AI tools and extensive manual edits. We are still working on writting and presentation. And we will release a formal version with detailed AI disclosure later on.} 
\end{abstract}

\newpage
{\small\tableofcontents}
\clearpage
\section{Introduction}\label{sec:intro}

In Yao's two-party communication model~\cite{yao}, Alice receives an
$n$-bit string $x$ and Bob receives an $n$-bit string $y$. Both know
the Boolean function $\F$, but each sees only one input. How many
bits must they exchange to compute $\F(x,y)$?

Consider Equality, which asks whether $x=y$. With shared randomness
(\emph{public coins}), two bits suffice. Alice and Bob assign each
string an independent uniform two-bit label. Alice sends the label of
$x$ to Bob, who accepts if it matches the label of $y$. Equal strings
always pass, and unequal strings pass with probability $1/4$.

What can we learn about a function from such a short protocol?
Write $\F(x,y)$ in row $x$ and column $y$ of a table. Any
choice of rows and columns forms a \emph{rectangle}. It is
\emph{monochromatic} if all its entries agree. For Equality, grouping
rows and columns by the first bit gives four equal blocks. In each off-diagonal
block the first bits differ, so the answer is always $0$.
Each such rectangle covers a quarter of the table.

Does a short protocol always force a large monochromatic rectangle?
A deterministic $c$-bit protocol partitions the table into at most
$2^c$ such rectangles, one per labeled leaf. The largest covers at
least a $2^{-c}$ fraction. Fixing public coins may leave errors in every
rectangle. Still, Hambardzumyan, Hatami and Hatami~\cite[Conjecture~I]{hhh}
conjectured that constant public-coin cost guarantees a monochromatic
rectangle of constant relative area.

We disprove this conjecture. Our total function on two $n$-bit inputs
has a one-way public-coin protocol with $O(1)$ bits and error at most $1/3$ per input.

The $1$s occupy only a $2^{-\Omega(n)}$ fraction of the table, so no
all-one rectangle can cover more. The $0$s fill almost the entire table,
as in Equality. What keeps all-zero rectangles small is the placement
of the $1$s. We show that they meet every rectangle of relative area
greater than $2^{-c n^{1/10}}$ for some universal $c>0$. Hence no
monochromatic rectangle exceeds this bound.

\subsection{Matrices and communication models}\label{sec:models}

Let $\F\colon\mathcal X\times\mathcal Y\to\bits$ be a total function on
finite nonempty sets. Its sign matrix $\M$ has entries $M_{xy}=2\F(x,y)-1$.
For monochromatic rectangles $\cA\times\cB$ and product distributions
$\mu_{\mathcal X}\times\mu_{\mathcal Y}$, define
\[
 \rect(\M)=\max_{\cA\times\cB}
       \frac{|\cA||\cB|}{|\mathcal X||\mathcal Y|},\qquad
 \wrect(\M)=\min_{\mu_{\mathcal X},\mu_{\mathcal Y}}
       \max_{\cA\times\cB}\mu_{\mathcal X}(\cA)\mu_{\mathcal Y}(\cB).
\]

\paragraph{Margin and dimension.}
Assign real unit vectors $\bu_x,\bv_y$ to rows and columns so that
$M_{xy}\ip{\bu_x}{\bv_y}>0$ for all $x,y$. The least possible dimension
is the \emph{sign-rank} $\sr(\M)$. The largest possible value of
$\min_{x,y}|\ip{\bu_x}{\bv_y}|$ is the \emph{margin}. Its reciprocal is
the \emph{margin complexity} $\mc(\M)$.

\paragraph{Communication.}
The cost of a protocol is the maximum number of bits exchanged
over all inputs and coin tosses.
Let $\pub(\F)$ be the minimum public-coin cost with error at most
$1/3$ per input. In $\pub^\to$ Alice sends one message and Bob outputs.
The private-coin cost $\priv(\F)$ allows interaction with independent
coins and requires success above $1/2$ per input. For families on $n$-bit inputs, $\BPP$, $\UPP$
and $\Rects$ require $\pub=O(1)$, $\priv=O(1)$ and
$\log(1/\wrect)\le(\log n)^{O(1)}$, respectively~\cite[Sections~4--6]{survey}.
All logarithms are binary. A family belongs to $\BPP$ exactly when
$\mc=O(1)$~\cite[Eq.~(3)]{ghis}.

\paragraph{Oracle queries.}
In the model of Babai, Frankl and Simon~\cite[Section~6]{bfs}, a
deterministic protocol can query the exact value of a predicate.
An $\mathsf{NP}$ query costs the least integer $h\ge1$~\cite[p.~12:2]{gkpw}
such that its $1$-set is a union of at most $2^h$ rectangles~\cite[Section~4.2.1]{thaler}.
An $\mathsf{RP}$ query costs the public-coin complexity of rejecting all
$0$-inputs and accepting each $1$-input with probability at least
$2/3$~\cite[Section~5.2]{survey}, with a minimum charge of one.
Write $\DN$ for the minimum worst-case sum of bits sent and $\mathsf{NP}$
query costs. The classes $\PNP$ and $\PRP$ allow polylogarithmic total
cost with the respective oracles.

\subsection{Main theorem and consequences}\label{sec:results}

Our matrices are indexed by $n$-bit strings. We determine the relative area of the
largest monochromatic rectangle up to constant factors in the exponent.
\begin{theorem}\label{th:main}
For every sufficiently large $n$ there is a symmetric
$2^n\times 2^n$ sign matrix $\M_n$ with positive diagonal such that
\[
 \mc(\M_n)=O(1),\qquad
 \rect(\M_n)=2^{-\Theta(n^{1/10})}.
\]
\end{theorem}
\proofloc{pf:main}{sec:mainproof}

\paragraph{Constant margin and sign-rank.}
Does constant margin guarantee constant dimension if we only need to
preserve signs? For Equality, label the strings by distinct integers.
The inner product $\ip{(1,i,i^2)}{(\tfrac12-j^2,2j,-1)}=\tfrac12-(i-j)^2$
is positive exactly when $i=j$. Normalizing the vectors preserves the
signs, so three dimensions suffice.

Theorem~\ref{th:main} rules out constant dimension for $\M_n$.
If $d=\sr(\M)$, Alon et al.~\cite[Theorem~1.3]{app} give a monochromatic
rectangle spanning at least a $2^{-(d+1)}$ fraction of each side.
Thus $\rect(\M)\ge 2^{-2(d+1)}$, and the rectangle bound alone gives
$\sr(\M_n)=\Omega(n^{1/10})$. Combining the spectral estimate behind this bound
with the sparsity of positive entries gives a larger exponent.
\begin{corollary}\label{co:rank}
The matrices constructed in Theorem~\ref{th:main} satisfy
\[
 \mc(\M_n)=O(1),\qquad \sr(\M_n)=\Omega(n^{3/5}).
\]
\end{corollary}
\proofloc{pf:rank}{sec:ranklower}

\paragraph{Communication classes.}
Let $\F_n$ be the Boolean function with sign matrix $\M_n$.
Since $\mc(\M_n)=O(1)$, the standard public-coin bound~\cite[Eq.~(3)]{ghis}
gives $\pub(\F_n)=O(\mc(\M_n)^2)=O(1)$, so $(\F_n)_n\in\BPP$.
The uniform distribution gives $\wrect(\M_n)\le\rect(\M_n)=2^{-\Theta(n^{1/10})}$,
which rules out $\Rects$. The other separations follow from
$\PRP\subseteq\PNP\subseteq\Rects$ and $\UPP\subseteq\Rects$.
\begin{corollary}\label{co:classes}
The family $(\F_n)_n$ witnesses
\[
 \BPP\not\subseteq\Rects,\qquad
 \BPP\not\subseteq\PNP,\qquad
 \BPP\not\subseteq\PRP,\qquad
 \BPP\not\subseteq\UPP .
\]
\end{corollary}
\proofloc{pf:classes}{sec:comm}

\begin{figure}[H]
\centering
\newcommand{\newsep}{\textcolor{red}{\nsubseteq}}
\newcommand{\priorsep}{\textcolor{blue}{\nsubseteq}}
\newcommand{\openentry}{%
  \vcenter{\hbox{\setlength{\unitlength}{1pt}%
    \begin{picture}(13,13)
      \put(6.5,6.5){\circle{13}}
      \put(6.5,6.5){\makebox(0,0){\normalfont ?}}
    \end{picture}}}}
\newcommand{\paddingcells}{\multicolumn{4}{c}{\cellcolor{black!12}}}
\setlength{\arraycolsep}{7.8pt}
\renewcommand{\arraystretch}{1.21}
\(\begin{array}{c|*{10}{c}}
 & \PRP_0 & \BPP & \UPP & \Rects_0 & \PRP & \mathsf{BPP} & \mathsf{PP} & \mathsf{UPP} & \PNP & \Rects \\ \hline
 \rule{0pt}{13.8pt}\PRP_0 & = & \subseteq & \openentry & \subseteq & \subseteq & \subseteq & \subseteq & \subseteq & \subseteq & \subseteq \\
 \BPP          & \newsep & = & \newsep & \newsep & \newsep & \subseteq & \subseteq & \subseteq & \newsep & \newsep \\
 \UPP          & \nsubseteq & \nsubseteq & = & \subseteq & \nsubseteq & \nsubseteq & \nsubseteq & \subseteq & \openentry & \subseteq \\
 \Rects_0      & \nsubseteq & \nsubseteq & \nsubseteq & = & \nsubseteq & \nsubseteq & \nsubseteq & \nsubseteq & \nsubseteq & \subseteq \\
 \PRP          & \paddingcells & = & \subseteq & \subseteq & \subseteq & \subseteq & \subseteq \\
 \mathsf{BPP}  & \paddingcells & \priorsep & = & \subseteq & \subseteq & \priorsep & \priorsep \\
 \mathsf{PP}   & \paddingcells & \nsubseteq & \nsubseteq & = & \subseteq & \nsubseteq & \nsubseteq \\
 \mathsf{UPP}  & \paddingcells & \nsubseteq & \nsubseteq & \nsubseteq & = & \nsubseteq & \nsubseteq \\
 \PNP          & \paddingcells & \nsubseteq & \nsubseteq & \nsubseteq & \subseteq & = & \subseteq \\
 \Rects        & \paddingcells & \nsubseteq & \nsubseteq & \nsubseteq & \nsubseteq & \nsubseteq & =
\end{array}\)\par
\small
\caption[Communication classes for total functions]{Communication classes for total functions.
For each gray cell, padding shows that the row class is not contained
in the column class.
\textcolor{red}{Red} marks the new separations and \textcolor{blue}{blue}
those from our earlier work~\cite[Figure~1]{ww}.
Since $\BPP\subseteq\mathsf{BPP}$, $\PRP_0\subseteq\PRP$ and
$\Rects_0\subseteq\Rects$, the family in Corollary~\ref{co:classes}
witnesses both groups of separations.
The black entries follow Hatami and Hatami~\cite[Figure~1]{survey},
where $\openentry$ marks an open question. See their survey for definitions and further references.}
\label{fig:classes}
\end{figure}

\paragraph{Public versus private randomness.}
By Paturi and Simon~\cite[Theorem~3]{ps},
$\priv(\F_n)=\log\sr(\M_n)+O(1)$. The $\Omega(n^{3/5})$ lower bound
in Corollary~\ref{co:rank} therefore forces $\Omega(\log n)$ bits even
for an interactive private-coin protocol that need only beat random guessing. This matches the $O(\log n)$ overhead in
Newman's simulation of public coins by private coins~\cite{newman}.
\begin{corollary}\label{co:coins}
The same functions $\F_n$ satisfy
\[
 \pub^\to(\F_n)=O(1),\qquad \priv(\F_n)=\Theta(\log n).
\]
\end{corollary}
\proofloc{pf:coins}{sec:comm}

\paragraph{Fixing the optimal margin.}
Hatami et al.~\cite[Question~1.4]{limits} and
G\"o\"os et al.~\cite[Open Problem~1.3]{ghis} ask whether $\mc$ alone
bounds $\sr$. A function can be unbounded on a bounded interval.
To rule out every such bound, we fix the exact value of $\mc$.
\begin{corollary}\label{co:exact}
There is a universal constant $c$ such that for every $k>0$
some sign matrix $\M$ satisfies
\[
 \mc(\M)=c,\qquad \sr(\M)>k .
\]
Consequently no function $\ff\colon[1,\infty)\to\R$ satisfies
$\sr(\M)\le\ff(\mc(\M))$ for all sign matrices $\M$.
\end{corollary}
\proofloc{pf:exact}{sec:exact}

\subsection{Main idea}\label{sec:idea}

\paragraph{Building the gap into the inputs.}
A few random coordinates distinguish strings that agree half the
time from strings that agree a quarter of the time. What about pairs
in between? Near any threshold, a few samples are unreliable.
Our encoding keeps every pair away from a common threshold.

Each string encodes a function on a curve over a
finite field of characteristic two. It is a sum of products $\fc\fl$
of a low-degree polynomial $\fc$ and a binary linear form $\fl$. If two functions agree on
at least a quarter of the curve, then outside a negligible set they
agree precisely where $s$ independent binary linear equations hold.
These points occupy a $2^{-s}+o(1)$ fraction of the curve. Thus
every pair agrees on at least $1/2-o(1)$ of the points (positive)
or at most $1/4+o(1)$ (negative).

As in Equality, the players use random labels. With public coins they
sample a uniform point and give each field value an independent random
sign. Alice sends the sign of her value. Its product with Bob's sign
has mean one for equal values and zero otherwise. Thus the agreement
fraction is an inner product of unit vectors, giving constant margin
after a threshold shift. A few trials suffice for each pair. Fixing
$O(n)$ trials preserves all signs at once, giving sign-rank $O(n)$.

\paragraph{Why every large rectangle contains a positive entry.}
Adding $\fc\fl$ preserves a function on the zeros of $\fl$, at least
$1/2-o(1)$ of the curve. Thus averaging over $\fc$ for fixed $\fl$
uses only positive entries. A signed combination of these averages
approximates uniform averaging. The curve equations identify small
subspaces on which inclusion--exclusion cancels Fourier terms.
For $a=\Theta(n^{1/10})$, the difference $\D$ has operator norm
$2^{-\Omega(a)}$. On a negative rectangle only the uniform term
remains, bounding the relative area by $\|\D\|_{\op}^2$.

Scaling $\D$ to equal $-1$ on negative entries lets us apply the
one-sided bound of Hart and Hosseini~\cite[Lemma~13]{hart}. The positive
fraction is at most $2^{-\Omega(a^{10})}$ and the total absolute weight
is $2^{O(a^4)}$, giving sign-rank $\Omega(a^{10}/a^4)=\Omega(a^6)$.

\paragraph{How to avoid all positive entries.}
Distinct functions forming a positive entry differ by
$\fc(\fl+\epsilon)$ for a bit $\epsilon$. We choose $O(a)$ points
so that disagreement at all of them forces $\fl$ to vanish on a
three-dimensional binary space. The two functions then have equal
sums over its eight points since $\fc$ has binary degree at most two.
We show that the sum depends only on the values on the curve, even
when the eight points lie off it. Color each possible value at each
position, including the sum, independently red or blue. For some
coloring the all-red rows and all-blue columns give a negative
rectangle of relative area $2^{-O(a)}$.

\subsection{Related work}\label{sec:related}

Even with $\mathsf{NP}$ queries, deterministic cost $c$ implies
$\rect\ge2^{-O(c)}$~\cite{gkpw,iw}. Chattopadhyay, Lovett and
Vinyals~\cite[Problem~6.1]{clv} asked if the bound holds for public coins. Wang and Wu~\cite[Theorems~1.1 and~B.1]{ww} gave a total
function with $\pub=\Theta(\log n)$ and $\rect\le2^{-\Omega(n)}$.
It lies outside both $\PNP$ and $\PRP$, answering questions of
G\"o\"os et al.~\cite[p.~12:14]{gkpw} and Pitassi, Shirley and Watson~\cite[p.~92:2]{psw}.

Our family rules out any positive lower bound on $\rect$ in terms of $\pub$ alone.
Together with Corollary~\ref{co:classes}, this answers Questions~8, 10
and~12 of Hatami and Hatami~\cite{survey} negatively.

Ben-David, Eiron and Simon~\cite[Corollary~20]{bes} proved
$\sr=O(n\mc^2)$ for $2^n\times 2^n$ matrices. Linial et al.~\cite[p.~460]{lmss}
asked whether the factor $n$ is necessary. At constant margin,
Hatami, Hosseini and Meng~\cite[Theorem~1.11]{hhm} attained linear
sign-rank for partial functions. G\"o\"os et al.~\cite[Theorem~1.1]{ghis} proved
constant sign-rank for fixed Hamming distance. For the Sherstov--Storozhenko
matrix~\cite{ss}, G\"o\"os et al.~\cite[Theorem~1]{algebraic} proved a
lower bound for restricted linear sketches.

Hart and Hosseini~\cite[Corollary~5]{hart} obtained
$\sr=\Omega(n/(\log n)^2)$ with $\mc=O(\log n)$. At constant margin,
$O(n)$ dimensions always suffice, and Corollary~\ref{co:rank} shows
that $\Omega(n^{3/5})$ can be necessary. Corollary~\ref{co:coins} proves
Conjecture~1.5 of G\"o\"os et al.~\cite{ghis} and, for $n=2^k$,
answers Question~6 of Hart and Hosseini~\cite{hart}.

\section{The construction}\label{sec:construction}

In this section, we encode each input as a function on a finite set
$\cN$ of nonzero points. The sign depends on the fraction of points
where the two functions agree. We sample the equations defining $\cN$ once for
the whole matrix. The proof of Theorem~\ref{th:main} fixes a single
choice at each length that gives both rectangle bounds.

\subsection{The points and the functions}\label{sec:space}

\paragraph{Parameters.}
For an integer $a\ge1$, put
\begin{equation}\label{eq:params}
 m=4a+4,\qquad h=a+2,\qquad \ell=3a+3,\qquad r=256a^3 .
\end{equation}
Given $n$, take the largest $a$ with $2r^2m^2(\ell+1)^2\le n$.
This expression counts the bits used below and has order $a^{10}$,
so $a=\Theta(n^{1/10})$. All probability estimates concern $a\to\infty$.

\paragraph{Coordinates.}
Let $q=2^r$, $\cE=\Fq^m$, and $\KK=\mathbb F_{q^m}$.
Fix an ordered basis $b_1,\ldots,b_m$ of $\KK$ over $\Fq$.
The linear forms
\begin{equation}\label{eq:coordinates}
 \fy_u(\bz)=\sum_{i=1}^m b_i^{q^u}z_i\qquad (0\le u<m)
\end{equation}
use indices modulo $m$. On $\cE$, $\fy_0$ is a bijection onto
$\KK$ and $\fy_u(\bz)=\fy_0(\bz)^{q^u}$. In a formal polynomial,
conjugation raises only the coefficients to the $q$th power.
It sends $\fy_u$ to $\fy_{u+1}$.

The \emph{coordinates} of a polynomial over $\KK$ are the unique
polynomials $\mathsf B_i$ over $\Fq$ in its expansion
$\sum_i b_i\mathsf B_i$. Over $\KK$ these span the same space as
the coefficient conjugates, since the change of basis matrix
$(b_i^{q^u})_{u,i}$ is invertible. Indeed, a nontrivial row relation
would give a nonzero polynomial $\sum_{u=0}^{m-1}c_u T^{q^u}$
vanishing on the basis and hence on all of $\KK$ by $\Fq$-linearity.
Its degree is below $q^m$. This also proves that the $\fy_u$ are
independent formal coordinates.

\paragraph{The curve.}
For $0\le i<m-1$, choose $\fq_i$ as a linear combination of all
coordinates of the polynomials in the list
\begin{equation}\label{eq:equations}
 \fy_0,\qquad \fy_0^{2^h},\qquad \fy_0^{2^h+1},\qquad
 \fy_0^{2^j}\fy_0^{2^k}\quad(0\le j,k<a).
\end{equation}
Choose all coefficients independently and uniformly in $\Fq$, even
for repeated entries. Set
\[
 \cN=\{\bz\in\cE\setminus\{\mathbf0\}\mid
               \fq_i(\bz)=0\ \text{for }0\le i<m-1\}.
\]
We will use binary linear functions that are nearly balanced on
$\cN$. For $\bx,\bz\in\cE$, let
\[
 \fl_{\bx}(\bz)=\Tr\Bigl(\sum_{i=1}^m x_i z_i\Bigr),\qquad
 \Tr(t)=\sum_{j=0}^{r-1}t^{2^j}\in\FF\quad(t\in\Fq).
\]
This pairing is nondegenerate, since the trace polynomial has degree
below $q$ and takes a nonzero value. Thus the $\fl_{\bx}$ are all
binary linear functionals on $\cE$.

The next lemma gives the point count and the bias bound needed for
sampling. Its proof also gives the pole bounds used in the algebraic
arguments. Let $d=2^h+1$ and $\delta=d^{m-1}$.
\begin{lemma}\label{le:curve}
With probability $1-o(1)$ the degree-$d$ homogenizations of the
$\fq_i$ define a smooth geometrically irreducible complete intersection
curve $\cC\subset\mathbb P^m$ of degree $\delta$. Its homogeneous
ideal is generated by these forms. The hyperplane at infinity meets
$\cC$ in $\delta$ distinct geometric points. Moreover,
\begin{equation}\label{eq:bias}
 |\cN|=q+O(2^{O(a^2)}\sqrt q),\qquad
 \max_{\bx\ne\mathbf0}
 \big|\E_{\bz\in\cN}(-1)^{\fl_{\bx}(\bz)}\big|
 \le 2^{-r/2+O(a^2)} .
\end{equation}
\end{lemma}
\apploc{pf:curve}{app:curve}

\paragraph{The function space.}
Put $\ff_{u,j}=\fy_u^{2^j}$. We use products within one group of
powers and between neighboring groups. This lets two consecutive
groups share a whole basis in the proof of the rectangle upper bound.
Let $\cA_0$ be the $\Fq$-span of the coordinates of
\begin{equation}\label{eq:list}
 \ff_{0,j}\ff_{v,k}\qquad (v\in\{0,1\},\ 0\le j,k\le\ell).
\end{equation}
Define two spaces of $\Fq$-valued functions on $\cN$ by
\[
 \cA=\cA_0|_\cN,\qquad
 \cV=\lin_{\Fq}\{\fc\fl_{\bx}\mid \fc\in\cA,\ \bx\in\cE\}.
\]
After extension of scalars to $\KK$, the space $\cA_{\KK}$ is spanned
by $\ff_{u,j}\ff_{u,k}$ and $\ff_{u,j}\ff_{u+1,k}$ for all $u,j,k$
in the indicated ranges, by~\eqref{eq:coordinates}. The list in
\eqref{eq:list} uses only $2m(\ell+1)^2$ coordinates over $\Fq$.

\subsection{The matrix on bit strings}\label{sec:input}

Order the list of coordinate polynomials lexicographically by
$(v,j,k)$ and then by basis index. Fix an ordered binary basis
of $\Fq$ and use it in each coordinate to list the $rm$ binary
basis vectors of $\cE$. Pair each such vector $\bx$ with each
coordinate polynomial $\fc$ in the list, in that order.
For a string $\bu\in\bits^n$, read one successive block of $r$ bits
per pair as the binary coordinates of a coefficient in $\Fq$.
Let $\mathsf e(\bu)$ be the sum of the products $\fc\fl_{\bx}$ on
$\cN$ with these coefficients. The encoding uses
\begin{equation}\label{eq:length}
 r\cdot rm\cdot2m(\ell+1)^2=2r^2m^2(\ell+1)^2=\Theta(a^{10})
\end{equation}
bits and ignores the rest. It is a binary linear surjection onto
$\cV$ by linearity of $\fl_{\bx}$ in $\bx$. Repetitions in the list
therefore give the same number of preimages for every function.

For $\pp,\pq\in\cV$, write
$\kappa(\pp,\pq)=\Pr_{\bz\in\cN}[\pp(\bz)=\pq(\bz)]$
under the uniform distribution. Fix $\tau=49/100$.
\begin{definition}\label{def:matrix}
The sign matrix $\M$ on $\cV\times\cV$ and the matrix $\M_n$
on $\bits^n\times\bits^n$ are given by
\[
 M_{\pp,\pq}=+1\ \Longleftrightarrow\ \kappa(\pp,\pq)\ge\tau,\qquad
 (\M_n)_{\bu,\bv}=M_{\mathsf e(\bu),\mathsf e(\bv)} .
\]
\end{definition}
Both matrices are symmetric with positive diagonal. Copying vectors
and restricting to one representative per fiber preserve both
margin and sign-rank. Taking full preimages preserves
relative area, and projecting any rectangle to the two sets of
functions can only increase it. Thus
\begin{equation}\label{eq:copies}
 \mc(\M_n)=\mc(\M),\quad\sr(\M_n)=\sr(\M),\quad
 \rect(\M_n)=\rect(\M).
\end{equation}
We work on $\cV$ below. All claims involving the curve assume the
conclusions of Lemma~\ref{le:curve}. Any further probability bounds
refer to the same draw in~\eqref{eq:equations}.

\section{An upper bound on margin complexity}\label{sec:margin}

In this section, we show that the agreement fraction stays a constant
distance from a common separating threshold. The same argument
identifies all differences that give positive entries.

\begin{theorem}\label{th:margin}
The matrix $\M$ of Definition~\ref{def:matrix} satisfies
$\mc(\M)=O(1)$.
\end{theorem}
\hereproof{pf:margin}

For a function $\pp$ on $\cN$, put
$\rho(\pp)=\Pr_{\bz\in\cN}[\pp(\bz)=0]$. We allow an extra
coefficient polynomial in the next lemma because the positive
differences can contain a constant shift of a trace.
Consider an expression on $\cE$ of the form
\begin{equation}\label{eq:expression}
 \pp=\fc_0+\sum_{(\fc,\bx)}\fc\fl_{\bx},\qquad
 \fc_0,\fc\in\cA_0,\quad\bx\in\cE ,
\end{equation}
where the sum runs over a finite list. Its trace expansion on $\cE$ is
\begin{equation}\label{eq:expansion}
 \pp(\bz)=\fc_0(\bz)+
 \sum_{i=1}^m\sum_{j=0}^{r-1}\mathsf v_{i,j}(\bz)z_i^{2^j},\qquad
 \mathsf v_{i,j}=\sum_{(\fc,\bx)}\fc\,x_i^{2^j}.
\end{equation}
Write $j_*=\lfloor r/12\rfloor$. If the restriction of $\pp$ vanishes
on $\cN$, a long interval of these coefficients must vanish there
as well. We use this fact to count functions and later to evaluate
a sum outside $\cN$.

\begin{lemma}\label{le:zeros}
For every expression~\eqref{eq:expression} the following hold.
\begin{enumerate}
\item If $\rho(\pp)\ge1/8$, then $\rho(\pp)=2^{-s}+o(1)$ for
some integer $s\ge0$, with uniform error.
\item If $\rho(\pp)\ge\tau$ and $\pp|_\cN\ne0$, then
$\pp|_\cN=\fc(\fl_{\by}+\epsilon)$ for some
$\fc\in\cA$, $\by\in\cE\setminus\{\mathbf0\}$ and $\epsilon\in\FF$.
\item If $\pp|_\cN=0$, then $\mathsf v_{i,j}|_\cN=0$ for
all $i$ and all $j_*\le j<r-j_*$.
\end{enumerate}
\end{lemma}
\apploc{pf:zeros}{app:zeros}

To bound margin complexity, we use a matrix whose entries have the
required signs and absolute value at least one. For any sign matrix
$\mathbf S$, write $\mathcal W_{\mathbf S}=\{\mathbf H\mid
S_{xy}H_{xy}\ge1\ \forall x,y\}$ for the set of such real matrices.
For unrestricted real vectors put
$\gamma_2(\mathbf H)=\min_{H_{xy}=\ip{\bu_x}{\bv_y}}
(\max_x\norm{\bu_x}_2)(\max_y\norm{\bv_y}_2)$.
Normalization~\cite[Lemma~3.1]{lmss} and rank factorization give
\[
 \mc(\mathbf S)=\min_{\mathbf H\in\mathcal W_{\mathbf S}}\gamma_2(\mathbf H),
 \qquad
 \sr(\mathbf S)=\min_{\mathbf H\in\mathcal W_{\mathbf S}}\rank_{\R}\mathbf H .
\]

The indicator vectors for the values at each point give a Gram
matrix of agreement fractions. One additional coordinate moves
the threshold to zero.
\proofstart{Theorem~\ref{th:margin}}{pf:margin}
Since $\kappa(\pp,\pq)=\rho(\pp-\pq)$, Lemma~\ref{le:zeros}(i) places every
agreement fraction of at least $1/8$ within $1/100$ of some $2^{-s}$
for large $a$. Thus
\begin{equation}\label{eq:gap}
 M_{\pp,\pq}=+1\ \Longrightarrow\ \kappa(\pp,\pq)\ge 0.49,
 \qquad M_{\pp,\pq}=-1\ \Longrightarrow\ \kappa(\pp,\pq)\le 0.26 .
\end{equation}
Indeed, $s=0,1$ give the first range and $s\ge2$ gives the second.
Let $\be_t$ denote the real standard basis vector for $t\in\Fq$
and set $\bv_{\pp}=|\cN|^{-1/2}\bigoplus_{\bz\in\cN}\be_{\pp(\bz)}$.
With $\K=(\kappa(\pp,\pq))_{\pp,\pq}$ and $\J$ the all-ones matrix,
\begin{equation}\label{eq:margin}
 \ip{\bv_{\pp}}{\bv_{\pq}}=K_{\pp,\pq},\qquad
 \mathbf H=\frac{200\K-75\J}{23}\in\mathcal W_{\M},\qquad
 \mc(\M)\le\gamma_2(\mathbf H)\le\frac{275}{23}<12 .
\end{equation}
The factor vectors are
$(\sqrt{200/23}\,\bv_{\pp},\sqrt{75/23})$ on the left and
$(\sqrt{200/23}\,\bv_{\pq},-\sqrt{75/23})$ on the right.
\end{proof}

\paragraph{How sparse are the positive entries?}
For the sign-rank lower bound we need the fraction of positive
entries to be exponentially small in the input length. Let
$g=|\cV|$ and $\eta=g^{-2}|\{(\pp,\pq)\mid M_{\pp,\pq}=+1\}|$.
\begin{lemma}\label{le:sparse}
We have $\log g=\Theta(n)$ and $\eta\le 2^{-\Omega(n)}$.
\end{lemma}
\hereproof{pf:sparse}

We count independent coefficients in the middle of the trace
expansion and then use the single product in Lemma~\ref{le:zeros}(ii)
to count positive differences.
\proofstart{Lemma~\ref{le:sparse}}{pf:sparse}
Over $\KK$ the space $\cA_{\KK}$ contains all
$\fy_u^{2^j}\fy_u^{2^k}$ with $0\le u<m$ and $0\le j<k<a$.
These are distinct monomials in the coordinates~\eqref{eq:coordinates}
of degree below $d$. A linear combination vanishing on $\cN$
vanishes on $\cC$ by B\'ezout's theorem~\cite[Chapter~I, Theorem~7.7]{ha},
since $d\delta<|\cN|$.
Its homogenization must be zero by the degree-$d$ generators in
Lemma~\ref{le:curve}. With the list size in~\eqref{eq:list}, this gives
$\dim_{\Fq}\cA=\Theta(ma^2)$.

By Lemma~\ref{le:zeros}(iii), the linear map taking an input function
to $(\mathsf v_{i,j}|_\cN)_{i,\,j_*\le j<r-j_*}$ does not depend
on its representation. It maps onto $\cA^{m(r-2j_*)}$.
Indeed, vary just $x_i$ in a summand $\fc\fl_{\bx}$, setting the
other coordinates to zero. The vectors $(x_i^{2^j})_j$ span the
whole coefficient space over $\Fq$, since a nonzero linear
combination of those powers has degree below $q$ and cannot vanish
at all $q$ field elements. We can therefore put any $\fc|_\cN$
in any one position and zero elsewhere. Together with~\eqref{eq:length},
\[
 n\ge\log g\ge r m(r-2j_*)\dim_{\Fq}\cA
 =\Omega(a^{10})=\Omega(n).
\]
Each row has at most $1+2|\cA||\cE|$ positive entries by
Lemma~\ref{le:zeros}(ii), including the diagonal. Hence
\[
 \eta\le \frac{1+2q^{\dim_{\Fq}\cA+m}}{g}
 \le 2^{O(a^6)-\Omega(a^{10})}.\qedhere
\]
\end{proof}

\section{An upper bound on monochromatic rectangles}\label{sec:rectupper}

In this section, we bound the area of a negative rectangle by
approximating the uniform average with a signed sum of averages
supported on positive entries. By Lemma~\ref{le:sparse}, even all
positive entries together occupy at most a $2^{-\Omega(n)}$ fraction.

\begin{theorem}\label{th:upper}
With probability $1-o(1)$, $\rect(\M)\le 2^{-\Omega(a)}$.
\end{theorem}
\hereproof{pf:upper}

For each $\bx\in\cE$, put
$\cH_{\bx}=\{\fc\fl_{\bx}\mid\fc\in\cA\}\subseteq\cV$.
By~\eqref{eq:bias}, $\fl_{\bx}$ vanishes on at least a $\tau$
fraction of $\cN$, including when $\bx=\mathbf0$. Thus all
pairs in a common coset of $\cH_{\bx}$ have positive sign.
Let $\bP_{\bx}$ average on each such coset, so
\[
 (\bP_{\bx})_{\pp,\pq}
 =\frac{\one[\pp-\pq\in\cH_{\bx}]}{|\cH_{\bx}|}.
\]
We keep track of the total absolute weight for the sign-rank bound.
Here $\|\cdot\|_{\op}$ is the Euclidean operator norm.
\begin{lemma}\label{le:avg}
With probability $1-o(1)$ there are real weights $\alpha_{\bx}$
summing to one such that
\[
 \D=\sum_{\bx\in\cE}\alpha_{\bx}\bP_{\bx}-\J/g
 \quad\text{satisfies}\quad
 \|\D\|_{\op}\le2^{-\Omega(a)},\qquad
 \sum_{\bx}|\alpha_{\bx}|\le|\cE|.
\]
\end{lemma}
\proofloc{pf:avg}{sec:weights}

On a negative rectangle the difference matrix $\D$ equals $-\J/g$.
This converts its norm bound into an area bound.
\proofstart{Theorem~\ref{th:upper}}{pf:upper}
For any negative rectangle $\cB\times\cB'$,
Lemma~\ref{le:avg} gives
\[
 \frac{|\cB||\cB'|}{g}
 =|\one_{\cB}^{\trans}\D\one_{\cB'}|
 \le\|\D\|_{\op}\sqrt{|\cB||\cB'|}.
\]
Dividing and squaring bounds the relative area by $\|\D\|_{\op}^2$.
The positive fraction is at most $2^{-\Omega(n)}$ by
Lemma~\ref{le:sparse}. Both bounds hold together with probability
$1-o(1)$.
\end{proof}

\subsection{The subspace of a character}\label{sec:characters}

For each $\Fq$-linear functional $\lambda$ on $\cV$, let
$\chi_\lambda(\pp)=(-1)^{\Tr(\lambda(\pp))}$.
A nonzero functional is onto $\Fq$, so the $g$ characters form
an orthogonal basis. Let $\cA^*$ denote the $\Fq$-linear maps
from $\cA$ to $\Fq$. Define $\Phi_\lambda\colon\cE\to\cA^*$ and
its associated binary space by
\[
 \Phi_\lambda(\bx)(\fc)=\lambda(\fc\fl_{\bx}),\qquad
 \cW_\lambda=(\ker\Phi_\lambda)^\perp,\qquad
 s=\dim_{\FF}\cW_\lambda .
\]
The map is binary linear and the perpendicular uses the trace pairing.
Since the subgroups
$\cH_{\bx}$ span $\cV$, every nonzero $\lambda$ has $s\ge1$.

Averaging $\chi_\lambda$ on a coset preserves it if
$\Phi_\lambda(\bx)=0$ and gives zero otherwise. Indeed, a nonzero
restriction of $\lambda$ maps the subgroup uniformly onto $\Fq$.
The eigenvalue of $\bP_{\bx}$ is therefore the average of
$(-1)^{\fl_{\bx}(\bv)}$ over $\bv\in\cW_\lambda$. With the Fourier
transform $\widehat\alpha(\bv)=\sum_{\bx}\alpha_{\bx}(-1)^{\fl_{\bx}(\bv)}$,
the eigenvalue of $\D$ for $\lambda\ne0$ is
\begin{equation}\label{eq:eig}
 2^{-s}\sum_{\bv\in\cW_\lambda}\widehat\alpha(\bv).
\end{equation}

\Needspace{12\baselineskip}
For small $s$, we want to cancel the contribution of $\bv=\mathbf0$.
The following lemma gives vectors that identify which subspaces
lie inside $\cW_\lambda$. All subspaces and dimensions in the lemma
are over $\FF$.
\begin{lemma}\label{le:family}
With probability $1-o(1)$ there is a family $\mathcal T$ of nonzero
subspaces of $\cE$ with a nonzero vector $\bz_{\cU}\in\cU$ for each
$\cU\in\mathcal T$. Write
$\mathsf d(\cS)=\sum_{\cU\in\cS}\dim\cU$ and
$\mathsf z(\cS)=\sum_{\cU\in\cS}\bz_{\cU}$ for $\cS\subseteq\mathcal T$.
For every $\lambda\ne0$ the following hold.
\begin{enumerate}
\item If $\mathsf d(\cS)\le a$, the sum of the spaces in $\cS$ is direct.
\item If $s\le a$, some $\cU\in\mathcal T$ lies in $\cW_\lambda$.
\item If $s+\mathsf d(\cS)\le a$, then $\mathsf z(\cS)\in\cW_\lambda$ if and
only if $\cU\subseteq\cW_\lambda$ for every $\cU\in\cS$.
\end{enumerate}
\end{lemma}
\apploc{pf:family}{app:family}

\subsection{Choosing the Fourier coefficients}\label{sec:weights}

A sharp cutoff in inclusion--exclusion can leave a large last term.
We average the cutoff over a binomial distribution. The resulting
factor in the generating polynomial cancels the effect of many
one-dimensional spaces.
\proofstart{Lemma~\ref{le:avg}}{pf:avg}
Fix a family as in Lemma~\ref{le:family}, put $t=\lfloor a/10\rfloor$,
and let $j$ count heads in $t$ independent fair tosses. Set
\begin{equation}\label{eq:fourier}
 \widehat\alpha(\mathsf z(\cS))=(-1)^{|\cS|}\Pr[t+j\ge \mathsf d(\cS)]
 \quad(\mathsf d(\cS)\le2t)
\end{equation}
and set all other coefficients to zero. For two distinct choices of $\cS$, the union has total dimension at
most $4t\le a$. Lemma~\ref{le:family}(i) makes the sum of its spaces
direct, so the two vector sums are distinct. Fourier inversion gives real weights
$\alpha_{\bx}=|\cE|^{-1}\sum_{\bv}\widehat\alpha(\bv)(-1)^{\fl_{\bx}(\bv)}$.
Thus $|\alpha_{\bx}|\le1$ and $\sum_{\bx}\alpha_{\bx}=\widehat\alpha(\mathbf0)=1$.

\paragraph{Step 1. Cancel the terms for $s\le a-2t$.}
Fix $\lambda\ne0$. List the members of $\mathcal T$ contained in
$\cW_\lambda$ with dimensions at most $2t$, and call their dimensions
$d_1,\ldots,d_k$. Their sum is at most $s$. Otherwise the first prefix
exceeding $s$ has sum at most $s+2t\le a$. Its spaces would form
a direct sum of dimension greater than $s$ inside $\cW_\lambda$ by
Lemma~\ref{le:family}(i). If $k=0$, the space guaranteed by part (ii)
has dimension greater than $2t$, so $s>2t$. By part (iii) only the
empty subset contributes to~\eqref{eq:eig}, giving $2^{-s}$.

For $k>0$, part (iii) restricts the sum to subfamilies of this list.
The coefficient of $Z^{2t}$ below sums their signs up to the random
cutoff, since the coefficient of $Z^{t-j}$ in $(1+Z)^t$ is $\binom tj$.
Thus~\eqref{eq:eig} equals
\[
 2^{-s-t}[Z^{2t}](1+Z)^t
        \frac{\prod_{i=1}^k(1-Z^{d_i})}{1-Z}.
\]
If $s\le t$ the degree is below $2t$. Otherwise cancel the denominator
with one factor, leaving a geometric sum bounded by $s$ on the unit
circle. Among the other factors let $u$ have degree one and $v$
have higher degree. Then $u+2v\le s-1$. Pair $\min(u,t)$ copies of
$1-Z$ with $1+Z$. Since $|1-Z^2|\le2$ on the circle, the coefficient
bound there gives absolute eigenvalue at most
\[
 s\,2^{-s+u+v-\min(u,t)}
 \le s\max\{2^{-t},2^{-s/2}\}\le a2^{-t/2}.
\]

\paragraph{Step 2. Count the terms for $s>a-2t$.}
Let $\mathcal B$ consist of all $\cS$ with $\mathsf d(\cS)\le2t$ and
$\mathsf z(\cS)\in\cW_\lambda$, and let $b=|\mathcal B|$.
Pair sums take at most $2^s$ values. Cauchy--Schwarz gives at least
$b^4/2^s$ ordered quadruples with equal pair sums. The union has total dimension at most $8t\le a$, so
Lemma~\ref{le:family}(i) gives a direct sum. Hence the pair sums agree
exactly when each space occurs an even number of times. For independent uniform signs $\epsilon_{\cU}$,
the polynomial
$\mathsf f=\sum_{\cS\in\mathcal B}\prod_{\cU\in\cS}\epsilon_{\cU}$
therefore has $\E\mathsf f^2=b$ and fourth moment equal to that count.

For a multilinear polynomial of degree at most $u$ in fair independent
signs, Bonami's inequality~\cite{bonami} gives
$\E\mathsf f^4\le9^u(\E\mathsf f^2)^2$. Indeed, split off the
last sign as $\mathsf f=\mathsf g+\epsilon\mathsf h$ and induct on
the number of signs, starting with constants. For $u>0$ write
$x=\E\mathsf g^2$ and $y=\E\mathsf h^2$. Since $\deg\mathsf h\le u-1$,
Cauchy--Schwarz gives
\[
 \E\mathsf f^4=\E\mathsf g^4+6\E[\mathsf g^2\mathsf h^2]+\E\mathsf h^4
 \le9^u(x^2+2xy+y^2/9)\le9^u(x+y)^2.
\]
Thus $b^4/2^s\le9^{2t}b^2$. Since $s>8t$, the absolute value
in~\eqref{eq:eig} is at most $2^{-s}b\le9^t2^{-s/2}<(9/16)^t<2^{-t/2}$.
The constant character has eigenvalue zero. We conclude that
\begin{equation}\label{eq:op}
 \|\D\|_{\op}\le a2^{-t/2}=2^{-\Omega(a)}.\qedhere
\end{equation}
\end{proof}

\section{A matching rectangle and the main theorem}\label{sec:rectlower}

In this section, we find a negative rectangle by comparing $O(a)$
field values on each side. Each comparison contributes a constant
factor to the area. We then fix the equations for the entire
family and prove Theorem~\ref{th:main}.

\subsection{An all-negative rectangle}\label{sec:negative}

\begin{theorem}\label{th:negative}
With probability $1-o(1)$ the matrix $\M$ contains an all-negative
rectangle of relative area $2^{-O(a)}$.
\end{theorem}
\hereproof{pf:negative}

Recall that a positive entry with $\pp\ne\pq$ has
$\pp-\pq=\fc(\fl_{\by}+\epsilon)$ on $\cN$ by
Lemma~\ref{le:zeros}(ii). Disagreement at a point forces
$\fl_{\by}$ to take the same bit $1+\epsilon$ there.
If a vector is the sum of an even number of such points,
$\fl_{\by}$ vanishes on it. We want this to happen on an entire
three-dimensional binary space. Summing the difference over
that space would leave only the sum of a polynomial of binary
degree at most two, which is zero.

\Needspace{11\baselineskip}
The eight points need not lie in $\cN$. To take the sum we use
a representative on $\cE$ of the form~\eqref{eq:expression}.
The next lemma ensures that only the values on $\cN$ matter.
\begin{lemma}\label{le:eight}
With probability $1-o(1)$ there is a three-dimensional binary
subspace $\cU\subseteq\cE$ such that
\begin{equation}\label{eq:eight}
 \lambda_{\cU}(\pp|_\cN)=\sum_{\bu\in\cU}\pp(\bu)
\end{equation}
defines an $\Fq$-linear functional on $\cV+\cA$ for all
representatives~\eqref{eq:expression}. Its restriction to $\cV$
is nonzero.
\end{lemma}
\apploc{pf:eight}{app:eight}

We first choose a few curve points whose sums give a basis of
$\cU$. Comparing one additional field value then excludes every
positive entry.
\proofstart{Theorem~\ref{th:negative}}{pf:negative}
Fix a basis $\bu_1,\bu_2,\bu_3$ of the space in Lemma~\ref{le:eight}.
Every $\bu\in\cE$ is a sum of $k=4m$ points of $\cN$, allowing
repetitions. Indeed, for independent uniform points $\bz_1,\ldots,\bz_k$
in $\cN$, character orthogonality gives
\[
 |\cE|\Pr\Big[\sum_i\bz_i=\bu\Big]
 =1+\sum_{\bx\ne\mathbf0}(-1)^{\fl_{\bx}(\bu)}
     \big(\E_{\bz\in\cN}(-1)^{\fl_{\bx}(\bz)}\big)^k .
\]
By~\eqref{eq:bias} the sum after the one is at most
$2^{mr-kr/2+O(ka^2)}=o(1)$ in absolute value. Fix such a sum
for each basis vector. Let $\cS$ be the set of distinct points
in the three sums, so $|\cS|\le12m$.

For $\pp\in\cV$ form the list
\[
 \big((\pp(\bz))_{\bz\in\cS},\ \lambda_{\cU}(\pp)\big).
\]
Suppose the lists for $\pp$ and $\pq$ differ in every position.
If $M_{\pp,\pq}=+1$, then $\pp\ne\pq$ and Lemma~\ref{le:zeros}(ii)
gives $\pp-\pq=\fc(\fl_{\by}+\epsilon)$. Then $\fl_{\by}$ takes
the bit $1+\epsilon$ throughout $\cS$. Each sum for a basis vector
uses an even number of terms counted with multiplicity, so
$\fl_{\by}|_{\cU}=0$. Choose a lift $\fc_0\in\cA_0$ of $\fc$.
By~\eqref{eq:eight},
\[
 \lambda_{\cU}(\pp-\pq)
 =\sum_{\bu\in\cU}\fc_0(\bu)(\fl_{\by}(\bu)+\epsilon)
 =\epsilon\sum_{\bu\in\cU}\fc_0(\bu)=0 .
\]
Each product in $\fc_0$ involves at most two binary linear factors.
In three binary coordinates, each expanded term misses a coordinate
and cancels when summed over its two values. This contradicts
disagreement in the last position.

Every position of the list is a nonzero linear functional on $\cV$.
For point evaluation, use a coordinate of $\fy_0^2$ nonzero at the
given point and multiply it by a trace taking value one there.
Lemma~\ref{le:eight} gives $\lambda_{\cU}|_{\cV}\ne0$ for the last position.
Each position is therefore uniform on $\Fq$ for a uniform input.
For independent uniform $\pp,\pq$, a union bound gives disagreement
in every position with probability at least
$1-(|\cS|+1)/q\ge1/2$.

Independently for each position and each possible field value,
choose red or blue with equal probability. Take rows whose lists
are entirely red and columns whose lists are entirely blue.
This rectangle is negative. Each pair differing everywhere enters
it with probability $4^{-(|\cS|+1)}$, so some coloring gives
\begin{equation}\label{eq:rectanglelower}
 \rect(\M)\ge\tfrac12\,4^{-(|\cS|+1)}\ge 2^{-24m-3}.\qedhere
\end{equation}
\end{proof}

\subsection{Proof of the main theorem}\label{sec:mainproof}

We choose a single coefficient list in~\eqref{eq:equations} for both
rectangle bounds and all four corollaries.
\proofstart{Theorem~\ref{th:main}}{pf:main}
By the union bound, the curve of Lemma~\ref{le:curve}, the subspaces
of Lemma~\ref{le:family}, and the functional of Lemma~\ref{le:eight}
exist together with probability $1-o(1)$. Fix one list with all
these properties. In particular it admits the signed average in
Lemma~\ref{le:avg} with the weights of~\eqref{eq:fourier}.
Copying the rows and columns preserves margin complexity and relative
rectangle area by~\eqref{eq:copies}. Thus Theorem~\ref{th:margin} gives
$\mc(\M_n)=O(1)$. The rectangle in~\eqref{eq:rectanglelower} gives the
lower bound. For the upper bound, positive rectangles have relative
area at most $\eta$, and negative ones have relative area at most
$\|\D\|_{\op}^2$ by the proof of Theorem~\ref{th:upper}. Substituting
the norm bound~\eqref{eq:op} gives
\[
 2^{-24m-3}\le\rect(\M_n)
 \le\max\{\eta,a^2\,2^{-\lfloor a/10\rfloor}\}
 =a^2\,2^{-\lfloor a/10\rfloor}
\]
for large $a$, since $\eta\le 2^{-\Omega(n)}$.
Every positive rectangle has relative area at most
$\eta<2^{-24m-3}$, so every largest rectangle is negative. Substituting
$m=4a+4$ and $a=\Theta(n^{1/10})$ proves the claimed exponent.

For a deterministic choice, construct both field extensions using
the first monic irreducible polynomial of the required degree in
lexicographic order and use the power bases in increasing order.
Order field elements by their coordinate strings. Enumerate the
coefficient lists of~\eqref{eq:equations} in lexicographic order.
Take the first list satisfying four conditions. The two rank tests for
smoothness and transversality in Appendix~\ref{app:curve}, Step~2,
must give full rank. On every binary space of dimension at most $a$,
the dimension bound and the decomposition of matrix solutions in
Lemma~\ref{le:tests} must hold. All $\fq_i$ must be binary linear on
a common three-dimensional space (Lemma~\ref{le:plane}).
Finally, check that the coefficient matrix on
$\fy_0^d,\ldots,\fy_{m-2}^d$ is invertible and use the rank test in
the proof of Lemma~\ref{le:relations} to verify that the specified
multiples of the equations span all relations within the lemma's
degree and factor limits. These finite tests succeed jointly with
probability $1-o(1)$. The choice is independent of the inputs.
We make no polynomial-time claim for the search.
For the finitely many smaller lengths take the all-positive matrix.
\end{proof}

\section{Sign-rank at constant margin}\label{sec:ranklower}

In this section, we prove the $\Omega(n^{3/5})$ sign-rank bound in
Corollary~\ref{co:rank}. Recall that $\M$ is indexed by the $g=|\cV|$
functions before we copy rows and columns. The bound on
$\sum_{\bx}|\alpha_{\bx}|$ in Lemma~\ref{le:avg} controls the average
absolute entry of $g\D$, as required by the following one-sided bound
with $+1$ for Boolean one.
\begin{lemma}[Hart and Hosseini]\label{le:hart}
Let $k\ge2$ be an integer and $b\ge1$. Suppose a $g\times g$ sign
matrix $\mathbf S$ has at most $(kb)^{-6k}g^2$ positive entries.
If a real $g\times g$ matrix $\mathbf A$ satisfies
\[
 A_{ij}\le-1\ \text{when }S_{ij}=-1,\qquad
 \frac1{g^2}\sum_{i,j}|A_{ij}|\le b,\qquad
 \norm{\mathbf A}_{\op}\le g/k ,
\]
then $\sr(\mathbf S)\ge k$.
\end{lemma}
\noindent See Hart and Hosseini~\cite[Lemma~13]{hart} for the proof.

The small positive fraction in Lemma~\ref{le:sparse} lets us take
$k$ of order $a^6$.
\proofstart{Corollary~\ref{co:rank}}{pf:rank}
The margin bound is part of Theorem~\ref{th:main}.
For the signed average in Lemma~\ref{le:avg}, set
$\bA=g\D=g\sum_{\bx}\alpha_{\bx}\bP_{\bx}-\J$.
Since each $\bP_{\bx}$ is supported on positive entries,
$A_{\pp,\pq}=-1$ whenever $M_{\pp,\pq}=-1$.
Each average has nonnegative entries and row sums one. Consequently,
\[
 \frac1{g^2}\sum_{\pp,\pq}|A_{\pp,\pq}|
 \le1+\sum_{\bx}|\alpha_{\bx}|\le 1+2^{rm}=:b,\qquad
 \|\bA\|_{\op}\le g\,2^{-\Omega(a)} .
\]
By Lemma~\ref{le:sparse}, $\eta\le2^{-c a^{10}}$ for some universal
$c>0$. Choose $k=\lfloor c a^{10}/(12rm)\rfloor$. Since $rm=\Theta(a^4)$,
we have $k=\Theta(a^6)$ and, for large $a$,
\[
 6k\log(kb)\le12krm\le c a^{10},\qquad
 \eta\le(kb)^{-6k},\qquad \|\bA\|_{\op}\le g/k .
\]
Lemma~\ref{le:hart} applies. By~\eqref{eq:copies},
$\sr(\M_n)=\sr(\M)\ge k=\Omega(n^{3/5})$.
\end{proof}

\section{A one-way protocol and an upper bound on sign-rank}\label{sec:rankupper}

In this section, we use one random experiment for both upper bounds.
A constant number of trials suffices to predict the sign of any
given entry. Fixing a linear number of trials preserves the signs
of all entries simultaneously.

\begin{lemma}\label{le:public}
The matrices $\M_n$ and their Boolean functions $\F_n$ satisfy
$\pub^\to(\F_n)=O(1)$ and $\sr(\M_n)=O(n)$.
\end{lemma}
\hereproof{pf:public}

The test assigns independent signs to distinct values at a sampled
point. Their product estimates the agreement probability.
\proofstart{Lemma~\ref{le:public}}{pf:public}
Alice encodes $\bu$ as $\pp=\mathsf e(\bu)$ and Bob encodes $\bv$
as $\pq=\mathsf e(\bv)$. Both are functions from $\cN$ to $\Fq$.
One trial $\Pi$ estimates the sign from their values at a common point.
\begin{enumerate}
\item With public coins, sample $\bz$ uniformly from $\cN$ and
independently assign each field value $t\in\Fq$ a uniform sign
$\mathsf s(t)$.
\item Alice sends the bit encoding $\mathsf s(\pp(\bz))$.
\item With independent probability $8/11$, Bob outputs
$\mathsf s(\pp(\bz))\mathsf s(\pq(\bz))$. Otherwise he outputs $-1$.
\end{enumerate}
The expected product is the agreement fraction $\kappa(\pp,\pq)$.
By~\eqref{eq:gap}, this fraction is at least $0.49$ on positive entries
and at most $0.26$ on negative ones. Hence
\[
 \E[\Pi(\bu,\bv)]=\frac{8\kappa(\pp,\pq)-3}{11},\qquad
 \Pr[\Pi(\bu,\bv)=(\M_n)_{\bu,\bv}]\ge\frac12+\frac{23}{550}.
\]
A constant number of independent trials in parallel followed by
majority vote gives error at most $1/3$. Bob converts the sign to
a bit.

For the rank bound use the same public coins and form the real vector
$\bw$ with $w_{\pp}=\mathsf s(\pp(\bz))$ for $\pp\in\cV$.
The matrix $\bw\bw^{\trans}$ records the products in the last step
before Bob's additional coin toss. Hence
$\E[\bw\bw^{\trans}]=\K$, the matrix of agreement fractions.
For $b$ independent copies let $\mathbf B=b^{-1}\sum_{i=1}^b
\bw_i\bw_i^{\trans}$. Hoeffding's inequality~\cite[Theorem~2]{hoeffding} and $g\le2^n$ give
\[
 \Pr\left[\max_{\pp,\pq}|B_{\pp,\pq}-K_{\pp,\pq}|\ge1/10\right]
 \le 2g^2\exp(-b/200)<1
\]
for $b=400(n+1)$. Fix a successful choice. Since the two ranges
in~\eqref{eq:gap} lie at distance at least $23/200$ from $3/8$,
$\mathbf B-(3/8)\J$ realizes $\M$ and has rank at most $b+1$.
Repeating rows and columns preserves sign-rank by~\eqref{eq:copies},
so $\sr(\M_n)=\sr(\M)=O(n)$.
\end{proof}

\section{Communication consequences}\label{sec:comm}

In this section, we prove Corollaries~\ref{co:classes}
and~\ref{co:coins}. Once we have the public-coin protocol, the
rectangle upper bound gives all four separations. The sign-rank
bounds quantify the cost of private coins.

\paragraph{From protocols to rectangles.}
For a total Boolean function $\F$ on two $n$-bit inputs with sign matrix $\M$, the product
method of Impagliazzo and Williams~\cite{iw} gives the following bound
in the oracle model of G\"o\"os et al.~\cite[Fact~5 and Lemma~10]{gkpw}.
\begin{equation}\label{eq:iw}
 \DN(\F)=\Omega\big(\log(1/\wrect(\M))\big).
\end{equation}
Thus $\PNP\subseteq\Rects$. To see why $\PRP\subseteq\PNP$, consider
an $\mathsf{RP}$ query of cost $h$. Sample $2n$ independent public
strings for its one-sided test. Each positive pair is missed by
all tests with probability at most $3^{-2n}$. Since $2^{2n}3^{-2n}<1$,
some choice accepts every positive pair at least once and no negative pair.
Each fixed test contributes at most $2^h$ accepting rectangles, so
one $\mathsf{NP}$ query of cost $h+O(\log n)$ returns the same bit.
Replacing every query preserves polylogarithmic cost.

For private coins, the characterization of Paturi and
Simon~\cite[Theorem~3]{ps} gives
\begin{equation}\label{eq:ps}
 \priv(\F)=\log\sr(\M)+O(1).
\end{equation}
For $d=\sr(\M)$ the rectangle bound of Alon et al.~\cite[Theorem~1.3]{app}
also gives $\wrect(\M)\ge 2^{-2(d+1)}$. For rational probabilities,
repeat each vector in proportion to its weight and apply the uniform
bound. Continuity gives the same bound for arbitrary probabilities.
Thus bounded private-coin cost implies $\log(1/\wrect(\M))=O(1)$, and
\begin{equation}\label{eq:inclusions}
 \PRP\subseteq\PNP\subseteq\Rects,\qquad
 \UPP\subseteq\Rects .
\end{equation}

The uniform distribution already violates the rectangle requirement.
\proofstart{Corollary~\ref{co:classes}}{pf:classes}
Since $\mc(\M_n)=O(1)$ by Theorem~\ref{th:main}, the bound
recorded by G\"o\"os et al.~\cite[Eq.~(3)]{ghis} gives
$\pub(\F_n)=O(\mc(\M_n)^2)=O(1)$. Thus $(\F_n)_n\in\BPP$.
The uniform distribution is a product distribution, so the rectangle
bound in Theorem~\ref{th:main} gives
\[
 \log\frac1{\wrect(\M_n)}
 \ge\log\frac1{\rect(\M_n)}
 =\Theta(n^{1/10}).
\]
This exceeds every fixed power of $\log n$ for large $n$.
Hence $(\F_n)_n$ lies outside $\Rects$ and, by~\eqref{eq:inclusions},
outside $\PNP$, $\PRP$ and $\UPP$. In particular,
\eqref{eq:iw} gives $\DN(\F_n)=\Omega(n^{1/10})$.
\end{proof}

\Needspace{10\baselineskip}
\paragraph{The optimal gap in bits.}
Taking logarithms turns the polynomial lower bound and the linear
upper bound on sign-rank into matching orders of communication.
\proofstart{Corollary~\ref{co:coins}}{pf:coins}
Lemma~\ref{le:public} gives $\pub^\to(\F_n)=O(1)$ and $\sr(\M_n)=O(n)$.
Corollary~\ref{co:rank} gives $\sr(\M_n)=\Omega(n^{3/5})$. Substituting
both bounds into $\priv(\F_n)=\log\sr(\M_n)+O(1)$ from~\eqref{eq:ps} gives
\[
 \tfrac35\log n-O(1)\le\priv(\F_n)\le\log n+O(1).\qedhere
\]
\end{proof}

\section{Unbounded sign-rank at fixed margin complexity}\label{sec:exact}

In this section, we prove Corollary~\ref{co:exact}. A fixed block
forces a common lower bound on margin complexity. We attain that
bound while keeping $\M_{n-2}$ as a submatrix, so the sign-rank
lower bound in Corollary~\ref{co:rank} survives.

\begin{proposition}\label{pr:fixedfamily}
There is a universal constant $c$ such that for every sufficiently
large $n$ there is a symmetric $2^n\times 2^n$ sign matrix
$\mathbf M'_n$ satisfying
\[
 \mc(\mathbf M'_n)=c,\qquad \Omega(n^{3/5})\le\sr(\mathbf M'_n)\le O(n) .
\]
$\mathbf M'_n$ has an optimal positive semidefinite realization
with all diagonal entries equal to $c$.
\end{proposition}
\hereproof{pf:fixedfamily}

\Needspace{7\baselineskip}
The same value of $c$ works for every target rank.
\proofstart{Corollary~\ref{co:exact}}{pf:exact}
Fix $c$ from Proposition~\ref{pr:fixedfamily}. For any $k>0$ choose
$n$ large enough that $\sr(\mathbf M'_n)>k$. Then $\mc(\mathbf M'_n)=c$.
For any proposed function $\ff$, taking $k>\max\{0,\ff(c)\}$
contradicts the proposed bound.
\end{proof}

\paragraph{Construction.}
Two copies of $\{0,1\}^{n-2}$ leave $2^{n-1}$ indices for a fixed
block $\mathbf B$.

Let $a_1=4$ and $a_i=24$ for $2\le i\le7$. Write $[t]=\{1,\ldots,t\}$. Index $\mathbf B$ by
$\mathcal Z=\prod_{i=1}^7[a_i]$ and set $B_{\mathbf z,\mathbf z'}=+1$
if the two words agree in at least one coordinate, and $-1$ otherwise.

\Needspace{13\baselineskip}
Let $\boldsymbol\sigma$ be the sign vector on $\mathcal Z$ with
$\sigma_{\mathbf z}=+1$ for $z_1\in\{1,2\}$ and $-1$ otherwise.
With $\one$ the all-ones vector of length $2^{n-2}$ and
$\J=\one\one^{\mathsf T}$, form
\begin{equation}\label{eq:enlargement}
 \mathbf S=
 \begin{pmatrix}
 \mathbf B & \boldsymbol\sigma\one^{\mathsf T} & -\boldsymbol\sigma\one^{\mathsf T}\\
 \one\boldsymbol\sigma^{\mathsf T} & \J & \M_{n-2}\\
 -\one\boldsymbol\sigma^{\mathsf T} & \M_{n-2}^{\mathsf T} & \J
 \end{pmatrix}.
\end{equation}
Since $|\mathcal Z|+2^{n-1}\le2^n$ for large $n$, repeat the first
row and the corresponding column together until the order is $2^n$.
Call the resulting sign matrix $\mathbf M'_n$.

The first four coordinates of the vectors realizing $\mathbf B$
will also give the signs in the two adjacent blocks. In
$\bigoplus_{i=1}^7\R^{a_i}$, put
\[
 \mathbf v_{\mathbf z}
 =\bigoplus_{i=1}^7\sqrt2\,(\mathbf e_{z_i}-\one_{a_i}/a_i),
 \qquad
 \mathbf w=\bigl((1,1,-1,-1)/2,\mathbf 0,\ldots,\mathbf 0\bigr),
\]
where $\one_{a_i}$ is the all-ones vector of length $a_i$.
Then $\ip{\mathbf v_{\mathbf z}}{\mathbf w}=\sigma_{\mathbf z}/\sqrt2$.
To force the optimum for the whole matrix, we need the following
optimality statement for $\mathbf B$.

\begin{lemma}\label{le:fixed}
The Gram matrix of the $\mathbf v_{\mathbf z}$ belongs to
$\mathcal W_{\mathbf B}$ and attains $\mc(\mathbf B)$, which equals
their common squared norm.
\end{lemma}
\hereproof{pf:fixed}

The two copies of each input use opposite multiples of $\mathbf w$.
Between the copies this subtracts a constant from the agreement
score. Against the fixed block it gives the prescribed signs.
\proofstart{Proposition~\ref{pr:fixedfamily}}{pf:fixedfamily}
For $\bx\in\bits^{n-2}$ use the unit vector
$\mathbf k_{\bx}=\bv_{\mathsf e(\bx)}$ from~\eqref{eq:margin}. Its inner
product with $\mathbf k_{\by}$ is the agreement fraction of
$\mathsf e(\bx)$ and $\mathsf e(\by)$.
Put $b=\sqrt{39/11}$ and $b'=\sqrt{104/11}$. In the order of
the blocks of~\eqref{eq:enlargement}, assign the vectors
\[
 (\bv_{\bz},\mathbf0),\qquad
 (b\bw,b'\mathbf k_{\bx}),\qquad
 (-b\bw,b'\mathbf k_{\bx}).
\]
Since $\sum_i1/a_i=1/2$, all squared norms equal $13$.
Across the two copies the inner product is
$13(8\ip{\mathbf k_{\bx}}{\mathbf k_{\by}}-3)/11$.
By~\eqref{eq:gap} it has sign $(\M_{n-2})_{\bx,\by}$ and magnitude
at least $13\cdot23/275>1$. Within a copy it is at least $b^2$
since agreement fractions are nonnegative. Against the fixed block
the scores are $\pm b\sigma_{\bz}/\sqrt2$ with $b/\sqrt2>1$.
Lemma~\ref{le:fixed} gives the unit gap on the first block.

Repeating the corresponding vector for each repeated index gives
a Gram matrix in $\mathcal W_{\mathbf M'_n}$ with diagonal $13$.
Restricting any realization to the first block gives the reverse bound,
\[
 13=\mc(\mathbf B)\le\mc(\mathbf M'_n)\le13 .
\]
For sign-rank, replace $\M_{n-2}$ in~\eqref{eq:enlargement} by a
minimum-rank realization and use its transpose in the opposite block.
The two all-positive blocks have rank one each. The rows and columns
indexed by $\mathcal Z$ add at most $2|\mathcal Z|$ to the rank.
Since repetition preserves sign-rank and $\M_{n-2}$ is a submatrix,
\[
 \sr(\M_{n-2})\le\sr(\mathbf M'_n)\le2\sr(\M_{n-2})+O(1).
\]
At length $n-2=\Theta(n)$, Corollary~\ref{co:rank} gives
$\sr(\M_{n-2})=\Omega(n^{3/5})$ and Lemma~\ref{le:public} gives
$\sr(\M_{n-2})=O(n)$.
\end{proof}

\Needspace{8\baselineskip}
To lower-bound $\mc(\mathbf B)$, we compare the average score on
pairs with exactly one agreement to the average on pairs with none.
\proofstart{Lemma~\ref{le:fixed}}{pf:fixed}
The inner product is
$\ip{\mathbf v_{\mathbf z}}{\mathbf v_{\mathbf z'}}
=2|\{i\mid z_i=z_i'\}|-1$, giving unit gap and squared norm $13$.
For each $i$ let $\mathbf D_i=(\J-\Id)/(a_i-1)$ on $[a_i]$.
Let $\mathbf T=\bigotimes_i\mathbf D_i$. Replacing $\mathbf D_i$
by the identity in this product gives $\mathbf T_i$. Put $c_i=1-2/a_i$, so
$\sum_i c_i=6$, and define
$\mathbf Z=\sum_i c_i\mathbf T_i-7\mathbf T$.

Each $\mathbf D_i$ has eigenvalue one on constants and $-1/(a_i-1)$
on their orthogonal complement. In the tensor subspace using the
complement exactly in the factors indexed by $\cA\subseteq[7]$,
the eigenvalue of $\mathbf Z$ has magnitude
\[
 \frac{1+\sum_{i\in\cA}c_i a_i}{\prod_{i\in\cA}(a_i-1)}
 =\frac{1+\sum_{i\in\cA}(a_i-2)}{\prod_{i\in\cA}(1+(a_i-2))}
 \le1 .
\]
Equality holds for $\cA=\varnothing$. The matrices $\mathbf T_i$
and $\mathbf T$ are stochastic and supported on exactly one and
zero agreements, respectively. For $l=\prod_i a_i$ and every
$\mathbf W=\mathbf U\mathbf V^{\mathsf T}\in\mathcal W_{\mathbf B}$,
the Frobenius inner product satisfies
\[
 13l\le\ip{\mathbf Z}{\mathbf W}_{\frob}
 \le\norm{\mathbf Z}_{\op}\norm{\mathbf U}_{\frob}\norm{\mathbf V}_{\frob}
 \le l\max_i\norm{\mathbf U_{i,*}}_2\max_j\norm{\mathbf V_{j,*}}_2 .
\]
Taking the minimum over factorizations and then over $\mathbf W$
gives $\mc(\mathbf B)\ge13$.
\end{proof}

\clearpage
\begin{appendices}
\section{Choosing the curve}\label{app:curve}

In this appendix, we prove Lemma~\ref{le:curve}. The powers in
\eqref{eq:equations} restrict the equations we may sample. We give
one smooth intersection in this family and use two nonzero minors
to control the probability of a singularity.

\proofstart{Lemma~\ref{le:curve}}{pf:curve}
Write $[Z_0:\cdots:Z_m]$ for projective coordinates, with
$z_i=Z_i/Z_0$ on the affine chart. Homogenize the $m-1$ equations
$\fq_i$ to degree $d=2^h+1$. Over an algebraic closure, test
the system both in $\mathbb P^m$ and on $Z_0=0$ in $\mathbb P^{m-1}$.
For the latter system set $Z_0=0$ before taking derivatives.
In each case we need the forms and all maximal Jacobian minors
to have no common projective zero.

\paragraph{Step 1. A choice with both ranks full.}
Take distinct nonzero scalars $\alpha_1,\ldots,\alpha_{m-1}$ over
the algebraic closure. In coordinates $T_0,\ldots,T_m$ use
\[
 T_i^d+\alpha_iT_m^d+T_0^d=0\qquad(1\le i<m).
\]
Any $m-1$ columns of the coefficient matrix of the powers are
independent. At a solution at least $m$ coordinates are nonzero,
including all $T_1,\ldots,T_m$ when $T_0=0$. Since $d$ is odd,
the Jacobian scales the corresponding columns by $T_i^{d-1}$,
giving both required ranks.

Set $T_0=Z_0$, $T_i=\fy_{i-1}(Z_1,\ldots,Z_m)+Z_0$ for $1\le i<m$
and $T_m=\fy_{m-1}(Z_1,\ldots,Z_m)$. The change is invertible by
\eqref{eq:coordinates}. On the affine chart the equations become
\[
 \fy_{i-1}^d+\fy_{i-1}^{2^h}+\fy_{i-1}+\alpha_i\fy_{m-1}^d=0 .
\]
By the conjugate expansion of~\eqref{eq:equations}, these belong
to the allowed span after extending scalars.

\paragraph{Step 2. Two finite rank tests.}
For either system let $p\in\{m+1,m\}$ be the number of variables,
$u=(m-1)(d-1)$ and $v=p(u-1)+1$. Multiply each form and each
maximal minor by every monomial bringing it to degree $v$.
Test whether the coefficient columns span all degree-$v$ forms.
Full rank rules out any common projective zero by evaluation.

To prove full rank for Step~1, first bring the forms and minors
to degree $u$ in the same way. Their common projective zero set
is still empty. We can choose $p$ linear combinations with this
property. At each step avoid the proper subspace of forms vanishing
identically on each component of the current intersection. The field
is infinite, so the dimension drops at every step until the
intersection is empty. These $p$ forms are a homogeneous system of
parameters in a polynomial ring and thus a regular sequence, since
the ring is Cohen--Macaulay~\cite[Lemmas~10.104.2 and~10.104.7]{stacks}.
The Hilbert series of the quotient is
$(1+T+\cdots+T^{u-1})^p$, by multiplying by $1-T^u$ for each form.
The degree-$v$ component is zero. This gives full rank for the test.

A full minor nonzero on this example is a nonzero polynomial in
the sampled coefficients of degree at most
$(m-1)\binom{v+p-1}{p-1}=2^{O(a^2)}$. The Schwartz--Zippel bound~\cite{schwartz,zippel}
over the sampling set $\Fq$ makes the total failure probability
$2^{O(a^2)}/q=o(1)$, even though the example used an extension field.

\paragraph{Step 3. Geometry and poles.}
The origin is an affine solution. By the Jacobian criterion~\cite[Lemma~10.137.6]{stacks} the
projective intersection is a smooth curve, and its intersection
with infinity is transverse. Its homogeneous coordinate ring over
the algebraic closure is a two-dimensional complete intersection.
It is Cohen--Macaulay, so the local ring at the vertex of the affine
cone has depth two. By Hartshorne's connectedness
lemma~\cite[Proposition~2.1]{conn}, deleting the closed point from
the spectrum of this local ring leaves a connected space. Disjoint components of the
projective curve would give cones meeting only at the vertex,
contrary to this connectedness. Smoothness precludes intersecting
components. Thus the curve is geometrically irreducible.
The cone is smooth off the vertex and has no embedded component
there, since its ring is Cohen--Macaulay. Hence its ideal is
radical and saturated. In particular, the defining forms generate
the homogeneous ideal, and the $\fq_i$ generate its affine ideal.

The Hilbert series is
$(1+T+\cdots+T^{d-1})^{m-1}/(1-T)^2$.
Comparing its coefficients in large degree $j$ with
$\delta j+1-g_{\cC}$ gives the degree $\delta=d^{m-1}$ and genus
$g_{\cC}$ with
\[
 2g_{\cC}-2=((m-1)d-m-1)\delta.
\]
Let $\cH$ be the set of geometric points at infinity. Transversality
gives $\delta$ distinct points and at most a simple pole at each
for every $z_i$. Every nonzero linear combination of the $z_i$,
even over the algebraic closure, has a simple pole somewhere.
Otherwise it is globally regular and hence constant, placing the
curve in a hyperplane. The homogeneous ideal has no linear form.

\paragraph{Step 4. Rational points and traces.}
For this smooth geometrically irreducible projective curve,
the Hasse--Weil bound~\cite{weil} gives
$\big|\#\cC(\Fq)-(q+1)\big|\le2g_{\cC}\sqrt q$
(see Stichtenoth~\cite[Theorem~5.2.3]{stich}).
Removing the origin and the rational points at infinity gives
$\big||\cN|-q\big|\le2g_{\cC}\sqrt q+\delta+2$.
Let $\ff$ be a rational function over $\Fq$ with $b$ geometric poles
of total order $b'$. Suppose $\ff$ cannot be written as
$\mathsf u^2+\mathsf u$ even after extending the constants to an
algebraic closure. Bombieri's estimate~\cite[Section~VI, Theorem~5]{bom},
as stated by Cohen et al.~\cite[Theorem~5]{ag}, gives
\[
 \left|\sum_{\substack{\bz\in\cC(\Fq)\\\bz\text{ not a pole of }\ff}}
   (-1)^{\Tr(\ff(\bz))}\right|\le(2g_{\cC}-2+b+b')\sqrt q .
\]
For $\ff=\sum_i x_i z_i$ with $\bx\ne\mathbf0$, a simple pole
excludes the exceptional form, whose poles all have even order.
Here $b=b'\le\delta$. Removing the other points at infinity and the
origin costs at most $\delta+1$. Since $g_{\cC}+\delta=2^{O(a^2)}$,
division by $|\cN|$ gives~\eqref{eq:bias}.
\end{proof}

\section{Zeros of sums of traces}\label{app:zeros}

In this appendix, we prove Lemma~\ref{le:zeros}. If an input
vanishes often, its high powers come from a short list of traces.
We first allow their coefficients to lie in extension fields.
Counting zeros will force the arguments of the traces back into
$\Fq$.

Let $\cH$ be the $\delta$ distinct points at infinity of the smooth
curve $\cC$ in Lemma~\ref{le:curve}. Write $\cL(u\cH)$ for the space of
rational functions on $\cC$ with poles only in $\cH$, each of
order at most $u$. We use constants in $\Fq$ unless we specify
an extension. A nonzero member has at most $u\delta$ zeros counted
with multiplicities, since its zeros and poles have the same
total degree~\cite[Theorem~1.4.11]{stich}. Products add the two pole bounds.
Put
\[
 b=\lceil\log(64\delta)\rceil,\qquad e=mb,\qquad
 \beta=(e+1)2^{\ell+e+1}.
\]
Then $\log\delta=(4+o(1))a^2$, $e=(16+o(1))a^3$ and
$\log(\beta\delta)=(16+o(1))a^3$. In particular
$e<j_*=\lfloor r/12\rfloor$ and $8\beta\delta<2^{j_*}$
for large $a$.

Use the expression~\eqref{eq:expression} with its chosen polynomial
representatives. The $\mathsf v_{i,j}$ in~\eqref{eq:expansion}
belong to $\cL(2^{\ell+1}\cH)$. Extend the index $j$ periodically
modulo $r$. On $\cE$ the identity $z_i^{2^r}=z_i$ permits this
cyclic shift when squaring the expansion. We apply no such identity
to the coordinate functions in the function field.

\subsection{From many zeros to binary equations}\label{sec:zeroargument}

We need a representation of the high coefficients as functions
on $\cC$. Over an extension field let $\mathsf T_r(X)=\sum_{j<r}X^{2^j}$,
where $j$ starts at zero.
\begin{lemma}\label{le:high}
Suppose $\rho(\pp)\ge1/8$. There are integers $0\le u_0,s\le e$,
functions $\fc_\nu\in\cL(2^{\ell+e+1}\cH)$ over $\overline{\Fq}$
and vectors $\by_\nu\in\overline{\Fq}^{\,m}$, $1\le\nu\le s$,
such that
\begin{equation}\label{eq:high}
 \mathsf w_{i,j}:=\mathsf v_{i,j-u_0}^{2^{u_0}}
 =\sum_{\nu=1}^s\fc_\nu y_{\nu,i}^{2^j}
 \qquad(1\le i\le m,\ j_*\le j<r).
\end{equation}
The functions and the vectors are each linearly independent over $\FF$.
\end{lemma}
\proofloc{pf:high}{sec:recurrence}

The argument below uses all binary shifts of the $s$ traces.
Their product gives a rational function of small pole degree.
\proofstart{Lemma~\ref{le:zeros}}{pf:zeros}
Assume $\rho(\pp)\ge1/8$. Lemma~\ref{le:high} supplies the shift $u_0$,
the coefficients $\fc_\nu$ and the vectors $\by_\nu$ for the high powers.
Set $\mathsf w_{i,j}=\mathsf v_{i,j-u_0}^{2^{u_0}}$ for every $0\le j<r$
and $\ff_\nu=\sum_i y_{\nu,i}z_i$. Completing the missing low powers
gives on $\cN$
\begin{equation}\label{eq:complete}
 \pp^{2^{u_0}}=\mathsf R+\sum_{\nu=1}^s\fc_\nu\mathsf T_r(\ff_\nu),
 \qquad
 \mathsf R=\fc_0^{2^{u_0}}+
 \sum_{i=1}^m\sum_{j<j_*}
 \Big(\mathsf w_{i,j}-\sum_\nu\fc_\nu y_{\nu,i}^{2^j}\Big)z_i^{2^j}.
\end{equation}
Here $\mathsf R\in\cL((\beta+2^{j_*})\cH)$.
On $\cN$ we have
$\mathsf T_r(\ff_\nu)^2+\mathsf T_r(\ff_\nu)=\ff_\nu^q+\ff_\nu
=\mathsf D_\nu$, where $\mathsf D_\nu=\sum_i(y_{\nu,i}^q+y_{\nu,i})z_i$.

\paragraph{Step 1. Recover the field of the coefficients.}
Over $\overline{\Fq}(\cC)$, introduce formal variables $t_\nu$
subject to $t_\nu^2+t_\nu=\mathsf D_\nu$. Consider
\[
 \mathsf G=\prod_{\boldsymbol\epsilon\in\FF^s}
 \Big(\mathsf R+\sum_{\nu=1}^s\fc_\nu(t_\nu+\epsilon_\nu)\Big).
\]
Successive monic division gives a unique remainder of degree at most
one in each variable. Translation of any $t_\nu$ by one preserves the
relations and permutes the factors. The remainder is therefore
translation invariant. Writing it as $\mathsf g_0+t_\nu\mathsf g_1$
forces $\mathsf g_1=0$. Thus the product is a rational function
independent of the chosen roots. Each term uses $2^s$ factors and
reduction introduces at most $2^s$ factors $\mathsf D_\nu$, so the
total pole degree is at most
\[
 2^s(\beta+2^{j_*}+1)\delta\le 2^{(16+256/12+o(1))a^3}=o(q).
\]
At each zero of $\pp$ in $\cN$ use the roots
$\mathsf T_r(\ff_\nu)$ in~\eqref{eq:complete}. Thus $\mathsf G$
has at least $|\cN|/8$ zeros and vanishes identically.

In the splitting field of the quadratics, one factor vanishes.
Each automorphism over $\overline{\Fq}(\cC)$ translates every root
by zero or one. Subtracting the image of that factor from the
factor itself gives a binary relation among the $\fc_\nu$. Their
independence forces every translation to vanish. The splitting
field is separable, since the derivatives are one. All the roots
therefore belong to the base function field. A nonzero
$\mathsf D_\nu$ would have a simple pole, whereas $t_\nu^2+t_\nu$
has only poles of even order. Thus $\mathsf D_\nu=0$.
Independence of the coordinate functions implies $\by_\nu\in\cE$.
The roots are now bits, so $\mathsf R=\sum_\nu\epsilon_\nu\fc_\nu$
for some $\boldsymbol\epsilon\in\FF^s$.

\paragraph{Step 2. Count simultaneous trace conditions.}
Equation~\eqref{eq:complete} now reads, at every point of $\cN$,
\begin{equation}\label{eq:allpoints}
 \pp^{2^{u_0}}=\sum_{\nu=1}^s\fc_\nu(\fl_{\by_\nu}+\epsilon_\nu).
\end{equation}
Exclude the zeros of all nonempty subset sums of the $\fc_\nu$.
These are nonzero rational functions, so we exclude at most
$2^s\beta\delta$ points. Elsewhere $\pp=0$ exactly when all
$\fl_{\by_\nu}=\epsilon_\nu$. The indicator of these equations is
\[
 2^{-s}\sum_{I\subseteq\{1,\ldots,s\}}
 (-1)^{\fl_{\sum_{\nu\in I}\by_\nu}(\bz)+\sum_{\nu\in I}\epsilon_\nu}.
\]
Each nonempty $I$ gives a nonzero vector by binary independence.
Using~\eqref{eq:bias} gives, uniformly,
\[
 |\rho(\pp)-2^{-s}|\le
 2^{-r/2+O(a^2)}+2^s\beta\delta/|\cN|=o(1).
\]

\paragraph{Step 3. Recover a single product or zero coefficients.}
If $\rho(\pp)\ge\tau$, then $s\le1$. For $s=1$ choose $i$ with
$y_{1,i}\ne0$. By~\eqref{eq:high} with $j=j_*$,
$\fc_1=\big(\mathsf v_{i,j_*-u_0}/y_{1,i}^{2^{j_*-u_0}}\big)^{2^{u_0}}$.
The function in parentheses restricts to a member of $\cA$.
Taking the unique $2^{u_0}$th root in~\eqref{eq:allpoints} proves
part (ii) on all of $\cN$. When $s=0$, that equation gives
$\pp|_\cN=0$. Conversely, $\rho(\pp)=1$ forces $s=0$.
Then~\eqref{eq:high} gives $\mathsf v_{i,j-u_0}=0$ on the curve
for $j_*\le j<r$. Since $u_0\le e<j_*$, the common interval
$j_*\le j<r-j_*$ in part (iii) follows.
\end{proof}

\subsection{Eliminating high powers}\label{sec:recurrence}

We cancel the last $b$ powers in each of the $m$ coordinates.
A pole comparison turns the resulting identity into a recurrence.
The long interval of indices then forces the coordinates of its
solutions in a suitable basis to be constants.
\proofstart{Lemma~\ref{le:high}}{pf:high}
We work over the function field and use the actual point values
only to prove the first identity.

\paragraph{Step 1. A relation from repeated squaring.}
Use the matrix over $\Fq(\cC)$ with rows $0\le u\le e$ and
columns $(i,j)$ for $1\le i\le m$, $r-b\le j<r$, whose entries
are $\mathsf v_{i,j-u}^{2^u}$. There are $e+1$ rows and $e$ columns.
Choose a minimal dependent set of rows. For $k+1$ chosen rows take
$k$ independent columns on these rows. The minors deleting each row
give a nonzero relation $(\mathsf p_u)_u$, zero outside the chosen
rows. It holds on all columns by their span, including the case of
a zero row with coefficient one. Each minor has at most $e$ factors.
Thus for $0\le j<r$,
\[
 \mathsf A_{i,j}=\sum_{u=0}^e\mathsf p_u\mathsf v_{i,j-u}^{2^u}
 \in\cL(\beta\cH),\qquad
 \mathsf A_{i,j}=0\quad(j\ge r-b).
\]
By cyclic shifting on $\cN$, the rational function
\[
 \mathsf B=\sum_u\mathsf p_u\fc_0^{2^u}
       +\sum_{i=1}^m\sum_{j=0}^{r-b-1}\mathsf A_{i,j}z_i^{2^j}
\]
agrees there with $\sum_u\mathsf p_u\pp^{2^u}$.
Its pole degree is at most $(\beta+2^{r-b-1})\delta<|\cN|/8$,
since $2^b\ge64\delta$ and $\beta\delta=o(q)$. It vanishes at
every zero of $\pp$ in $\cN$, so $\mathsf B=0$ on $\cC$.

\paragraph{Step 2. Separate the leading poles.}
Suppose $j\ge j_*$ is largest with some $\mathsf A_{i,j}\ne0$.
Take a basis $(\mathsf c_\nu)_\nu$ for the span of these coefficients
over $\overline{\Fq}$. Write
\[
 \mathsf A_{i,j}=\sum_\nu\mathsf c_\nu a_{\nu i},\qquad
 \sum_i\mathsf A_{i,j}z_i^{2^j}=\sum_\nu\mathsf c_\nu\ff_\nu^{2^j},
 \qquad \ff_\nu=\sum_i a_{\nu i}^{1/2^j}z_i .
\]
The coefficient matrix has full row rank. Choose a point at
infinity where one of these nonzero linear forms has a simple pole.
By elimination on the leading Laurent coefficients, choose the basis
$\mathsf c_\nu$ with distinct orders at this point. The change of
basis induces an invertible constant change on the $\ff_\nu$ after
taking roots, so at least one still has a pole. The orders of the
$\mathsf c_\nu$ lie between $-\beta$ and $\beta\delta$.

Terms with a pole in $\ff_\nu$ have distinct orders
$\ord(\mathsf c_\nu)-2^j\le\beta\delta-2^j$.
All remaining terms of $\mathsf B$ have order at least
$-\beta-2^{j-1}$. Since $2^j>8\beta\delta$, the unique lowest
order cannot cancel. This contradicts $\mathsf B=0$.
Thus $\mathsf A_{i,j}=0$ for every $j\ge j_*$.

\paragraph{Step 3. A basis with constant transition matrix.}
Let $u_0$ and $u_0+t$ be the first and last indices with
$\mathsf p_u\ne0$. Then $\mathsf w_{i,j}=\mathsf v_{i,j-u_0}^{2^{u_0}}$
satisfies
\[
 \sum_{u=0}^{t}\mathsf p_{u_0+u}\mathsf w_{i,j-u}^{2^u}=0
 \qquad(j_*\le j<r).
\]
For $t=0$ this gives the empty representation. Otherwise put
\[
 \mathbf b_{i,j}=(\mathsf w_{i,j},\mathsf w_{i,j-1}^2,\ldots,
                  \mathsf w_{i,j-t+1}^{2^{t-1}})^{\trans},\qquad
 \mathbf b_{i,j+1}=\bA\mathbf b_{i,j}^{[2]} .
\]
Here $[2]$ denotes entrywise squaring. The first row of $\bA$ is
$(\mathsf p_{u_0+1},\ldots,\mathsf p_{u_0+t})/\mathsf p_{u_0}$ and the
others are the first $t-1$ coordinate rows. Thus $\bA$ is invertible.
All entries of the columns belong to $\cL(2^{\ell+e+1}\cH)$ because
$u_0+t\le e$.

Add the $m$ columns for each successive $j$ starting at $j_*$.
Once the dimension stops increasing, the span is closed under
$\mathbf b\mapsto\bA\mathbf b^{[2]}$, so it never increases again.
If the initial span is zero all columns vanish. Otherwise choose a
basis matrix $\bU$ of $s\le t$ columns from $j_*\le j\le j_*+t$.
Its image satisfies $\bA\bU^{[2]}=\bU\mathbf D$ with $\mathbf D$
invertible, since squaring preserves nonzero minors.

Write any column through $j_*+t+1$ as $\bU\mathbf c$.
Shift this column and the basis columns together by $p=\lfloor r/2\rfloor$
rounds, which is possible since $j_*+t+1+p<r$.
The shifted basis remains independent and the new coefficients are
the $2^p$th powers of the old ones. By Cramer's rule each new
coefficient is a ratio of two functions in
$\cL(e\,2^{\ell+e+1}\cH)$, with total pole degree at most
$2e\,2^{\ell+e+1}\delta<2^p$. A nonconstant function raised to
this power has pole degree at least $2^p$. Thus $\mathbf c$ is
constant, and evaluation at the rational origin shows that its entries
belong to $\Fq$. This applies in particular to every column of
$\mathbf D$.

\paragraph{Step 4. Make the transition pure squaring.}
Over an extension of $\Fq$ choose an invertible $\mathbf R$ with
$\mathbf D\mathbf R^{[2]}=\mathbf R$. To see existence,
let $k$ be $r$ times the order in $\mathrm{GL}_s(\Fq)$ of
$\mathbf D\mathbf D^{[2]}\cdots\mathbf D^{[2^{r-1}]}$.
The map $\mathsf T(\bv)=\mathbf D\bv^{[2]}$ has
$\mathsf T^k=\mathrm{id}$ on $\mathbb F_{2^k}^s$. The sums
$\sum_{u=0}^{k-1}\mathsf T^u(\bv)$ are fixed vectors and span
that space over $\mathbb F_{2^k}$. Otherwise a nonzero row annihilates
all sums. Substituting $\bv=x\be_i$ gives a polynomial of degree
below $2^k$ vanishing throughout the field, with linear coefficient
the $i$th entry of the row. This forces every entry to vanish.
Use independent fixed vectors as columns of $\mathbf R$.

Now $\bA(\bU\mathbf R)^{[2]}=\bU\mathbf R$. In this basis the
coordinates square at every step. Take $\fc_\nu$ to be entry $\nu$
of the first row of $\bU\mathbf R$, and $y_{\nu,i}$ the unique
$2^{j_*}$th root of coordinate $\nu$ of $\mathbf b_{i,j_*}$ in
this basis. They have the required pole and constant-field bounds.
Reading the first entry at round $j$ gives~\eqref{eq:high}.
If a function is a binary sum of others, add its vector to the
corresponding vectors and delete that term. The same operation with
the roles exchanged removes any dependence among the vectors.
Both operations preserve~\eqref{eq:high} by additivity of squaring
and strictly decrease the number of terms.
\end{proof}

\section{Subspaces from the curve equations}\label{app:family}

We prove Lemma~\ref{le:family} by bounding the dimension of a space
of symmetric matrices and showing equality for small $\cW_\lambda$.

\subsection{Two tests on symmetric matrices}\label{sec:tests}

For a binary space $\cY\subseteq\cE$ let $\sym(\cY)$ be the
tensors in $\cY\otimes_{\FF}\cY$ fixed by interchanging the factors.
In a basis they are symmetric matrices. For binary linear functions
$\ff,\mathsf g$ with values in an extension field and a tensor
$\bB=\sum_j\by_j\otimes\by'_j$, put
$\bB(\ff,\mathsf g)=\sum_j\ff(\by_j)\mathsf g(\by'_j)$.

In $\fq_i^2$ replace each product $\ff\mathsf g$ of binary linear
forms by $\bB(\ff,\mathsf g)$. This is possible by~\eqref{eq:equations}
since squares of binary linear forms remain binary linear.
The resulting binary linear map $\mathsf R_i\colon\sym(\cE)\to\Fq$
is determined by $\mathsf R_i(\by\otimes\by)=\fq_i(\by)^2$.
Indeed the tensor squares span, since expanding the square of a sum
recovers each symmetric off-diagonal pair. Put
\[
 \cD_{\cY}=\{\bB\in\sym(\cY)\mid \mathsf R_i(\bB)=0
                    \text{ for every }0\le i<m-1\}.
\]
In any binary basis of $\cY$, write
$\mathsf R_i(\bB)=\sum_{j\le k}\gamma_{i,jk}B_{jk}$.

Squaring the coefficients separates the binary components of solutions over $\Fq$.
\begin{lemma}\label{le:tests}
With probability $1-o(1)$, for every binary $\cY$ of dimension
$s\le a$ the following hold.
\begin{enumerate}
\item $\dim_{\FF}\cD_{\cY}\le s$.
\item If a symmetric matrix $\bB$ over $\Fq$ satisfies
\begin{equation}\label{eq:squaretests}
 \sum_{j\le k}\gamma_{i,jk}^{2^p}B_{jk}=0
 \qquad(0\le i<m-1,\ 0\le p<2a),
\end{equation}
then $\bB\in\cD_{\cY}\otimes_{\FF}\Fq$.
\end{enumerate}
\end{lemma}
\proofloc{pf:tests}{sec:randomtests}

The next step uses the overlapping groups of powers
in~\eqref{eq:list}. They define a single symmetric trilinear form
whose slices satisfy~\eqref{eq:squaretests}.
\begin{lemma}\label{le:tensor}
Assume the two conclusions of Lemma~\ref{le:tests}. For
$\dim_{\FF}\cW_\lambda\le a$ we have
$\dim_{\FF}\cD_{\cW_\lambda}=\dim_{\FF}\cW_\lambda$.
\end{lemma}
\proofloc{pf:tensor}{sec:tensor}

We first show how to recover whole subspaces from individual
vectors. In the rest of this proof all dimensions are binary.
\proofstart{Lemma~\ref{le:family}}{pf:family}
Assume Lemma~\ref{le:tests} and let $\mathcal T$ consist of the
inclusion-minimal nonzero spaces $\cU$ of dimension at most $a$
with $\dim\cD_{\cU}=\dim\cU$. Choose any nonzero
$\bz_{\cU}\in\cU$. For $\lambda\ne0$ and $s\le a$, Lemma~\ref{le:tensor}
gives $\dim\cD_{\cW_\lambda}=\dim\cW_\lambda=s\ge1$. Thus
$\cW_\lambda$ contains a minimal such space, proving (ii).

If equality holds for $\cU,\cU'$ with $\dim(\cU+\cU')\le a$,
it holds for their sum and intersection, and
\begin{equation}\label{eq:blocksum}
 \cD_{\cU+\cU'}=\cD_{\cU}+\cD_{\cU'} .
\end{equation}
Indeed, a symmetric matrix is supported on a subspace exactly when
its column space lies there. Thus
$\cD_{\cU}\cap\cD_{\cU'}=\cD_{\cU\cap\cU'}$, and
\[
 \dim\cU+\dim\cU'
 =\dim(\cD_{\cU}+\cD_{\cU'})+\dim\cD_{\cU\cap\cU'}
 \le\dim(\cU+\cU')+\dim(\cU\cap\cU')=\dim\cU+\dim\cU'.
\]
For any direct sum $\cY$ of members of $\mathcal T$ of total
dimension at most $a$, \eqref{eq:blocksum} makes every matrix
in $\cD_{\cY}$ block diagonal in the combined basis.
If $\mathcal Z\subseteq\cY$ satisfies equality, the columns of all
matrices in $\cD_{\mathcal Z}$ span $\mathcal Z$, since a smaller
span would violate Lemma~\ref{le:tests}(i). A nonzero column in a
block $\cU$ lies in $\mathcal Z\cap\cU$. This intersection satisfies
equality, so minimality gives $\cU\subseteq\mathcal Z$.
Thus $\mathcal Z$ is a sum of whole blocks.

Now take $\cS\subseteq\mathcal T$ with $\mathsf d(\cS)\le a$.
Add its spaces one by one. If the next one meets the direct
sum of the preceding spaces nontrivially, the intersection satisfies
equality, so the new space lies in that sum. By the block argument
and minimality it is already one of the blocks, a contradiction.
This proves (i). For (iii), intersect this direct sum with
$\cW_\lambda$. Under the dimension hypothesis, the intersection
satisfies equality and hence is a sum of whole blocks.
The vector $\mathsf z(\cS)$ has a nonzero component in every block.
It lies in the intersection exactly when all blocks do.
\end{proof}

\subsection{The distribution of the tests}\label{sec:randomtests}

We compute the joint law on one subspace and then take a union
bound over bases. No independence across subspaces is needed.
\proofstart{Lemma~\ref{le:tests}}{pf:tests}
Fix a binary basis $\bw_1,\ldots,\bw_s$ of $\cY$ with $1\le s\le a$.
For each $i$, the coefficient vector $(\gamma_{i,jk})_{j\le k}$
is uniform in $\Fq^{s(s+1)/2}$, independently for different $i$.
To see this, squaring preserves uniform coefficients, and we may
check the span of the resulting tests over $\KK$. From
\eqref{eq:equations} we obtain the products
$\ff_{0,j}\ff_{0,k}$ for $1\le j,k\le a$ after squaring.
The columns $(\ff_{0,j}(\bw_i))_{i=1}^s$ span $\KK^s$.
Indeed, $\fy_0(\bw_i)$ are binary independent. A nontrivial relation
among the first $s$ powers, starting at $j=0$, would give a nonzero
linearized polynomial of degree at most $2^{s-1}$ with $2^s$ roots.
Squaring all columns preserves rank. Hence the bilinear evaluations
read every symmetric matrix coordinate, as claimed.

A failure of (i) gives $s+1$ independent binary matrices annihilated
by every test. They stay independent over $\Fq$. Counting bases and
ordered lists of matrices bounds the probability of any failure by
\[
 \sum_{s=1}^a q^{ms}2^{s^2(s+1)}q^{-(m-1)(s+1)}
 =\sum_{s=1}^a 2^{s^2(s+1)}q^{s+1-m}=o(1).
\]

For (ii), applying $p$ inverse squarings to~\eqref{eq:squaretests}
gives $\mathsf R_i(\bB^{[2^{-p}]})=0$, with the tests extended
linearly over $\Fq$. Let $k$ be the dimension of the binary span
of the entries of $\bB$. If $k\ge2a$, its first $2a$ inverse
squares, starting at $p=0$, are independent over $\Fq$.
Choose $2a$ binary independent entries, square all the rows
$2a-1$ times and reverse their order. The preceding linearized
polynomial argument gives an invertible minor. Thus the probability
of such a solution on any space is at most
\[
 \sum_{s=1}^a q^{ms+s(s+1)/2-2a(m-1)}=o(1).
\]
If $0<k<2a$, expand $\bB=\sum_{j=1}^k\theta_j\bB_j$ in a binary
basis of its entries. The first $k$ equations now give
$\sum_j\theta_j^{2^{-p}}\mathsf R_i(\bB_j)=0$.
The same invertibility implies every binary $\bB_j$ lies in
$\cD_{\cY}$. The conclusion is automatic for $k=0$.
Both tests are independent of the binary basis since changes of
binary coordinates commute with squaring.
\end{proof}

\subsection{A common trilinear form}\label{sec:tensor}

The functional $\lambda$ only uses values on $\cN$.
Its dependence on a trace factor is determined by the restriction
of that trace to $\cW_\lambda$.
\proofstart{Lemma~\ref{le:tensor}}{pf:tensor}
Write $\cW=\cW_\lambda$. Take a binary basis
$\bw_1,\ldots,\bw_s$ with $1\le s\le a$, the zero case being immediate.
For a function $\ff$ on $\cE$ put
$\operatorname{ev}(\ff)=(\ff(\bw_i))_{i=1}^s$.
Since $\bx\mapsto\operatorname{ev}(\fl_{\bx})$ maps onto $\FF^s$ with kernel
$\ker\Phi_\lambda$, there is a unique $\Fq$-linear map
$\boldsymbol\eta\colon\cA\to\Fq^s$ satisfying
\[
 \lambda(\fl_{\bx}\fc)=\operatorname{ev}(\fl_{\bx})^{\trans}\boldsymbol\eta(\fc).
\]
Indeed, evaluate on a preimage of each coordinate vector.
Extend scalars to $\KK$. As $x_i$ ranges over $\Fq$, the vectors
$(x_i^{2^j})_{0\le j<r}$ span $\KK^r$ since a nonzero linear combination
of the powers has degree below $q$ and cannot vanish on all of $\Fq$.
Setting the other coordinates to zero thus isolates each $z_i^{2^j}$
in the trace expansion. By linearity,
\begin{equation}\label{eq:factor}
 \ff\fc\in\cV_{\KK},\qquad
 \lambda(\ff\fc)=\operatorname{ev}(\ff)^{\trans}\boldsymbol\eta(\fc)
\end{equation}
for $\fc\in\cA_{\KK}$ and any $\KK$-linear combination $\ff$ of
the $z_i^{2^j}$, $0\le j<r$. Products inside $\lambda$ are
restricted to $\cN$.

\paragraph{Step 1. Use the common group of powers.}
For fixed $u$, the vectors $\operatorname{ev}(\ff)$ for
$\ff\in\mathcal F_u=\{\ff_{u,j}\mid0\le j\le\ell\}$ span $\KK^s$
since $\fy_u(\bw_1),\ldots,\fy_u(\bw_s)$ are binary independent.
A nontrivial dependence among the first $s$ columns would give a nonzero
linearized polynomial of degree at most $2^{s-1}$ vanishing on their
$2^s$ binary sums.
Any two members of $\mathcal F_u\cup\mathcal F_{u+1}$ have product
in $\cA_{\KK}$. Thus $\lambda(\ff\mathsf g\mathsf p)$ respects
all linear relations among the vectors in the first position by
\eqref{eq:factor}, and in each other position by symmetry.
It defines a unique symmetric trilinear form on $\KK^s$.
Adjacent forms agree on all triples from their common spanning
group, so they give one form $\mathsf T$.
Conjugation sends each group to the next and fixes $\lambda$
as a map defined over $\Fq$. Hence $\mathsf T$ has coefficients
in $\Fq$. For every generating product we have
\begin{equation}\label{eq:slice}
 \boldsymbol\eta(\mathsf g\mathsf p)
 =\mathsf T(\cdot,\operatorname{ev}(\mathsf g),\operatorname{ev}(\mathsf p))
\end{equation}
in coefficient coordinates, by testing on a spanning group.
The first argument can now come from any group.

\paragraph{Step 2. Apply the squared equations.}
For a binary dual vector $\bu$ consider the matrix
$\bB=\mathsf T(\bu,\cdot,\cdot)$. We claim it satisfies
\eqref{eq:squaretests} on $\cW$. By conjugation, $\fq_i^2$
expands into products within single groups, allowing equal factors.
The resulting test agrees with $\mathsf R_i$ on all tensor squares
and hence on all symmetric matrices.
Raising the expansion to $2^p$ for $0\le p<2a$ uses indices at
most $h+1+p\le\ell$ and raises its test coefficients to $2^p$
because the basis is binary. Multiply $\fq_i^{2^{p+1}}=0$ on
$\cN$ by any $\ff\in\mathcal F_0$ and apply $\lambda$.
By~\eqref{eq:factor} and~\eqref{eq:slice} the result is
\eqref{eq:squaretests} with first argument $\operatorname{ev}(\ff)$.
These span, so the equations hold for $\bu$.

\paragraph{Step 3. Recover the whole subspace.}
Expand $\mathsf T$ in a binary basis of $\Fq$ into binary forms
$\mathsf T_j$. By Lemma~\ref{le:tests}(ii) each slice of each
$\mathsf T_j$ lies in $\cD_{\cW}$. Let $\cY_j$ be the span of
the columns of all its slices. By symmetry the kernel of
$\bu\mapsto\mathsf T_j(\bu,\cdot,\cdot)$ is the annihilator of
$\cY_j$. The space of these slices has dimension $\dim\cY_j$ and
lies in $\cD_{\cY_j}$. Lemma~\ref{le:tests}(i) now gives
$\dim\cD_{\cY_j}=\dim\cY_j$. Since all these spaces $\cY_j$ lie in
$\cW$ of dimension at most $a$, the sum rule~\eqref{eq:blocksum}
gives $\dim\cD_{\cY}=\dim\cY$ for $\cY=\sum_j\cY_j$.
If $\cY\ne\cW$, choose $\bx$ with $\fl_{\bx}$ zero on $\cY$
and nonzero on $\cW$. By~\eqref{eq:slice} and the spanning products,
$\boldsymbol\eta(\fc)$ lies in the scalar extension of $\cY$ for
every $\fc$. Hence $\lambda(\fl_{\bx}\fc)=0$ for all $\fc$,
contrary to $\bx\notin\ker\Phi_\lambda$. This proves $\cY=\cW$.
\end{proof}

\section{A sum determined by the values on the curve}\label{app:eight}

In this appendix, we prove Lemma~\ref{le:eight}. We choose a binary
space on which all the curve equations are linear. On this space the
eight-point sum kills every equation multiplied by a linear function.
We first reduce low-degree relations to these products, then handle
the large powers in the trace separately.

The equations have binary degree at most two. Making their quadratic
terms vanish on a fixed three-dimensional space imposes only three
conditions per equation.
\begin{lemma}\label{le:plane}
With probability $1-o(1)$ there is a three-dimensional binary space
$\cU\subseteq\cE$ on which every $\fq_i$ is binary linear.
\end{lemma}
\hereproof{pf:plane}

\paragraph{Polynomials with at most three factors.}
Work in $\KK[\fy_0,\ldots,\fy_{m-1}]$ with ordinary degree cutoff
$d_*=3\cdot 2^{48a^3}$. Define
\[
 \cP=\lin_{\KK}\left\{\prod_{\nu=1}^s\fy_{i_\nu}^{2^{j_\nu}}
 \ \middle|\ 0\le s\le3,\quad 0\le i_\nu<m,\quad j_\nu\ge0,\quad
                 \sum_{\nu=1}^s2^{j_\nu}\le d_*\right\}.
\]
We allow repetitions. Replacing the $\fy_i$ by the $z_i$ gives
the same space, since each power of two preserves invertibility of
the coordinate change~\eqref{eq:coordinates} applied entrywise.
Let $\cI=(\fq_0,\ldots,\fq_{m-2})$ be the ideal of the equations.
For $0\le i<m-1$, $0\le k<m$ and $j,u\ge0$, form the span
\begin{equation}\label{eq:relations}
 \cR=\lin_{\KK}\{\fq_i^{2^j}\mathsf D\mid
 \mathsf D=1\ \text{or}\ \fy_k^{2^u},\quad d2^j+\deg\mathsf D\le d_*\}.
\end{equation}
Each equation has at most two factors in each term, so
$\cR\subseteq\cP\cap\cI$. The reverse inclusion lets us sum a
polynomial over $\cU$ even when it is only known to vanish on $\cN$.

\begin{lemma}\label{le:relations}
With probability $1-o(1)$ the coefficient matrix of the $\fq_i$ on
$\fy_0^d,\ldots,\fy_{m-2}^d$ is invertible and $\cP\cap\cI=\cR$.
\end{lemma}
\apploc{pf:relations}{app:relations}

We use the zero coefficients in Lemma~\ref{le:zeros}(iii) to separate
the terms above the cutoff. For each such term we only need to
interpolate one binary linear factor at the eight points.
\proofstart{Lemma~\ref{le:eight}}{pf:eight}
Assume the conclusions of Lemmas~\ref{le:curve}, \ref{le:plane}
and~\ref{le:relations}, which hold simultaneously with probability
$1-o(1)$. Fix $\cU$ as in Lemma~\ref{le:plane}.

\paragraph{Step 1. Sum low-degree polynomials.}
If $\ff\in\cP$ vanishes on $\cN$, its restriction to $\cC$
has poles of total order at most $d_*\delta<|\cN|$ by
Lemma~\ref{le:curve} and~\eqref{eq:bias}. Thus it vanishes
identically~\cite[Theorem~1.4.11]{stich}.
Dehomogenizing the ideal of $\cC$ gives $\ff\in\cI$, so
Lemma~\ref{le:relations} expresses $\ff$ as a sum of terms
from~\eqref{eq:relations} with coefficients in $\KK$. On $\cU$ each
term is a product of at most two binary linear functions. Every
monomial in the three binary coordinates misses at least one coordinate
and sums to zero in characteristic two. We have proved
\begin{equation}\label{eq:lowsum}
 \ff\in\cP,\quad\ff|_\cN=0
 \quad\Longrightarrow\quad \sum_{\bu\in\cU}\ff(\bu)=0 .
\end{equation}

\paragraph{Step 2. Rotate the powers in each trace.}
Suppose an expression $\pp$ in~\eqref{eq:expression} vanishes on
$\cN$. Recall $j_*=\lfloor r/12\rfloor$. Raising~\eqref{eq:expansion}
to $2^{j_*}$ shifts the powers cyclically on $\cE$ because $z_i^{2^r}=z_i$.
Thus on $\cE$,
\[
 \pp^{2^{j_*}}=\fc_0^{2^{j_*}}+
 \sum_{i=1}^m\sum_{j=0}^{r-1}\mathsf w_{i,j}z_i^{2^j},\qquad
 \mathsf w_{i,j}=\mathsf v_{i,(j-j_*)\bmod r}^{\,2^{j_*}} .
\]
For $2j_*\le j<r$ we have $j_*\le j-j_*<r-j_*$. By
Lemma~\ref{le:zeros}(iii) each such $\mathsf w_{i,j}$ vanishes
on $\cN$. Removing these terms leaves a polynomial vanishing
there, with at most three factors per monomial and degree at most
$2^{\ell+j_*+1}+2^{2j_*}<d_*$. Its sum is zero by~\eqref{eq:lowsum}.

For the removed terms fix a basis $\bu_1,\bu_2,\bu_3$ of $\cU$ and
write $\xi_i=\fy_0(\bu_i)$. The $\xi_i$ are binary independent since
$\fy_0$ is injective. The matrix $(\xi_i^{2^k})_{1\le i\le3,\,0\le k\le2}$
is invertible. A column relation would give a nonzero binary linear
polynomial of degree at most four with eight roots. Thus on $\cU$
we can express $z_i^{2^j}$ as a $\KK$-linear combination of
$\fy_0,\fy_0^2,\fy_0^4$ by matching values on the basis.
Each of the three products with $\mathsf w_{i,j}$ still vanishes
on $\cN$ and has degree at most $2^{\ell+j_*+1}+4<d_*$.
Applying~\eqref{eq:lowsum} separately shows that every removed term
also sums to zero. Consequently
\[
 \Big(\sum_{\bu\in\cU}\pp(\bu)\Big)^{2^{j_*}}=0 .
\]
The sum vanishes on differences of representatives, proving that
\eqref{eq:eight} defines a linear functional on $\cV+\cA$.

\paragraph{Step 3. Find a nonzero value.}
Choose $\bx$ with $\fl_{\bx}$ taking values $0,0,1$ on the ordered
basis, using the nondegenerate trace pairing. Then
\[
 \sum_{\bu\in\cU}\fl_{\bx}(\bu)\fy_0(\bu)^3
  =\sum_{s,t\in\FF}(\xi_3+s\xi_1+t\xi_2)^3
  =\xi_1^2\xi_2+\xi_1\xi_2^2\ne0 .
\]
The coordinates of $\fy_0^3$ occur in~\eqref{eq:list}. At least one
of them multiplied by $\fl_{\bx}$ gives a nonzero value on $\cV$.
\end{proof}

It remains to find the space used above. Two candidate spaces share
a constraint only when their intersection has dimension at least two.
\proofstart{Lemma~\ref{le:plane}}{pf:plane}
For each $i$ the map
$(\bv,\bw)\mapsto\fq_i(\bv+\bw)+\fq_i(\bv)+\fq_i(\bw)$
is alternating and binary bilinear. On distinct unordered pairs
of basis vectors its values are independent uniform field elements
whenever the space has dimension at most $a$. Their squares are the off-diagonal coefficients $\gamma_{i,jk}$.
The proof of Lemma~\ref{le:tests} shows that the full coefficient
vector is uniform for each fixed basis and independent across $i$.
Squaring is a bijection of $\Fq$.

A fixed three-dimensional binary space passes all tests with
probability $p=q^{-3(m-1)}$. If two spaces intersect in dimension
$j$, extend a common basis of their intersection to a basis of
each. Their union gives a basis of the sum of dimension at most
six, and exactly $\binom j2$ pairs are repeated. The joint
probability is therefore $p^2 q^{(m-1)\binom j2}$.

Let $s$ count the spaces passing all tests. For a fixed first space
and a uniformly chosen second space, the probability of intersection
dimension at least $j$ is $O(q^{-mj})$ for $1\le j\le3$. There
are constantly many candidate $j$-spaces in the first, and the
second contains any particular one with probability
$\prod_{i=0}^{j-1}(8-2^i)/(q^m-2^i)$. Hence
\[
 \Pr[s=0]\le\frac{\E[s^2]}{\E[s]^2}-1
 \le O(q^{-2m}q^{m-1}+q^{-3m}q^{3(m-1)})=o(1).\qedhere
\]
\end{proof}

\section{Relations among products of three powers}\label{app:relations}

In this appendix, we prove Lemma~\ref{le:relations}. We first choose
binomial equations so that a substitution by powers of one variable
detects almost all the required independent monomials. Some products
of four factors collapse to three when two factors coincide. Adding
one term to each equation separates these extra relations.

\paragraph{Weights of monomials.}
Recall $h=a+2$, $d=1+2^h$ and $d_*=3\cdot 2^{48a^3}$. Set
\[
 \theta=2^{1/4}/2,\qquad p=\lfloor\theta h\rfloor,\qquad
 b=\lfloor\theta^2 h\rfloor,\qquad w=\lfloor\theta^3 h\rfloor .
\]
All three integers are in $[1,a-1]$ for large $a$. For $0\le i<m-1$
take $p_i=p$ for even $i$ and $p_i=b$ for odd $i$. Define
$\rho_0=1$ and $\rho_{i+1}=\rho_i d/(1+2^{p_i})$.
Represent $\fy_i^{2^j}$ by the pair $(i,j)$ for $0\le i<m$, $j\ge0$.
The weight and degree of a list of pairs are respectively
$\sum_\nu 2^{j_\nu}\rho_{i_\nu}$ and $\sum_\nu 2^{j_\nu}$.
Concatenation represents multiplication. Merging two copies of
$(i,j)$ into $(i,j+1)$ preserves the monomial and both sums.

The recurrence for $\rho_i$ gives equal weight to the two lists
\[
 \cL_{i,j}=\big((i,j),(i,j+h)\big),\qquad
 \cB_{i,j}=\big((i+1,j),(i+1,j+p_i)\big).
\]
For $u\in\{j,j+h\}$, $v\in\{j,j+p_i\}$ put $k_i=(i+m/2)\bmod m$ and
\[
 \cT_{i,j,u,v}=\big((i,u),(i+1,v),(k_i,j),(k_i,j+w)\big).
\]
\Needspace{13\baselineskip}
The first part of the next lemma lists all relations we must count.
The second part supplies distinct weights after we add the extra terms.

\begin{lemma}\label{le:short}
The following hold for all sufficiently large $a$.
\begin{enumerate}
\item Two lists of at most three pairs each, of degree at most $d_*$
and of equal weight, can be transformed into one another by the
following replacements, up to merging repeated pairs. Replace
$\cL_{i,j}$ by $\cB_{i,j}$ or conversely, adjoining to both sides
either no pair, one common pair, or one pair from each of
$\cL_{i,j},\cB_{i,j}$. All intermediate degrees are at most $d_*$.
\item The lists $\cT_{i,j,u,v}$ have distinct weights. None has
the weight of a list of at most three pairs.
\end{enumerate}
\end{lemma}
\apploc{pf:short}{app:short}

We bound the dimension of $\cR$ and the rank of the map from $\cP$
to the quotient by $\cI$ separately. Their lower bounds add up to
$\dim\cP$.
\proofstart{Lemma~\ref{le:relations}}{pf:relations}
For a list $\mathsf G=(\fq_0,\ldots,\fq_{m-2})$, let $\cI(\mathsf G)$
be the ideal generated by its equations and $\cR(\mathsf G)$ the
span of their multiples in~\eqref{eq:relations}.

\paragraph{Step 1. Count relations for binomials.}
Take $\fq_i^0=\fy_i^d+\fy_{i+1}^{1+2^{p_i}}$, with superscript $0$
marking this choice. Let $l$ be a common positive denominator of
the $\rho_i$. Substituting $\fy_i=T^{l\rho_i}$ sends $\fq_i^0$
to zero and sends each monomial to $T$ raised to $l$ times its weight.
Let $\cS$ consist of one monomial of $\cP$ per distinct weight.
Form the indexed list $\cH$ of
\begin{equation}\label{eq:exception}
 \mathsf H_{i,j,u,v}=\fy_i^{2^u}\fy_{i+1}^{2^v}(\fq_i^0)^{2^j},
 \qquad 2^u+2^v+d2^j\le d_* ,
\end{equation}
where $u,v$ are as in $\cT_{i,j,u,v}$. Both monomials in each
$\mathsf H_{i,j,u,v}$ have a repeated factor, so they belong to $\cP$.

Compare each monomial with its representative in $\cS$ by
Lemma~\ref{le:short}(i). A replacement with at most one common
pair gives a difference in $\cR(\mathsf G^0)$ by~\eqref{eq:relations}.
One with two common pairs gives precisely~\eqref{eq:exception}.
Summing the differences along the sequence gives
\begin{equation}\label{eq:dimrelation}
 \dim\cP\le|\cS|+\dim\cR(\mathsf G^0)+|\cH|.
\end{equation}

\paragraph{Step 2. Separate the extra relations.}
For an indeterminate $t$ take
\[
 \fq_i^t=\fq_i^0+t\fy_{k_i}^{1+2^w},\qquad
 \mathsf J_{i,j,u,v}=\fy_i^{2^u}\fy_{i+1}^{2^v}
                       \fy_{k_i}^{2^j}\fy_{k_i}^{2^{j+w}} .
\]
Both choices of equations belong to the span of~\eqref{eq:equations}
over $\KK(t)$ by coefficient conjugation and $p_i,w<a$.
By Lemma~\ref{le:short}(ii) the monomials of $\cS$ together with
all $\mathsf J_{i,j,u,v}$ in the index range of~\eqref{eq:exception}
are independent modulo $\cI(\mathsf G^0)$. Substitution would
otherwise give a nontrivial dependence among distinct powers of $T$.

To transfer this independence to $\cI(\mathsf G^t)$, order monomials
first by total degree and then lexicographically with
$\fy_0>\cdots>\fy_{m-1}$. Replace a leading factor $\fy_i^d$ by
the remaining terms of $\fq_i^t$. Each replacement decreases the
order. Two replacements in distinct variables can be applied in
either order to the original two factors, yielding the same expansion.
Two choices in the same variable agree. Induction on the order gives
a unique remainder, extended linearly to polynomials. Every monomial
multiple of an equation reduces to zero, and each replacement
subtracts such a multiple. Hence the kernel of reduction is the ideal.

The remainders have coefficients in $\KK[t]$ and specialize at
$t=0$ to the binomial remainders. A minor witnessing independence at
zero is nonzero over $\KK(t)$. Moreover, in this quotient
$\mathsf H_{i,j,u,v}=t^{2^j}\mathsf J_{i,j,u,v}$.
Thus $\cS$ together with the list $\cH$ gives $|\cS|+|\cH|$
independent images of elements of $\cP$.

\paragraph{Step 3. Return to the random equations.}
Let $\Delta$ be the determinant of the coefficient matrix of the
$\fq_i$ on $\fy_0^d,\ldots,\fy_{m-2}^d$.
It has degree at most $m-1$ in the sampled coefficients and equals
one at $\mathsf G^0$ and $\mathsf G^t$. When $\Delta\ne0$, row
reduction makes the leading coefficient matrix the identity.
The only other degree-$d$ term is a multiple of $\fy_{m-1}^d$,
so the same reduction defines a remainder map
$\pi_{\mathsf G}$ on $\cP$. We show that with probability $1-o(1)$,
\[
 \Delta\ne0,\qquad
 \dim\cR(\mathsf G)\ge\dim\cR(\mathsf G^0),\qquad
 \rank\pi_{\mathsf G}\ge|\cS|+|\cH|.
\]
For the second inequality take a maximal nonzero minor of the columns
in~\eqref{eq:relations} at $\mathsf G^0$. Its degree is at most
$d_*\dim\cP$. For the last bound take a minor nonzero at
$\mathsf G^t$ from Step 2. We bound its degree after clearing denominators.

Each normalized coefficient has denominator $\Delta$ and numerator
of degree at most $m$. For a monomial $\mathsf D$ of degree at most
$d_*$, each replacement decreases the integer
\[
 (d_*+1)\deg\mathsf D+\sum_{i=0}^{m-2}\deg_{\fy_i}\mathsf D .
\]
Indeed a drop in degree outweighs any increase in the sum, and an
equal-degree replacement moves $d$ powers to $\fy_{m-1}$.
Each expansion path has at most $(d_*+1)^2$ steps. Multiplying each
remainder by $\Delta^{(d_*+1)^2}$ therefore gives a nonzero minor of
degree at most $m(d_*+1)^2\dim\cP$.

Since $\dim\cP\le (1+m(1+\lfloor\log d_*\rfloor))^3=a^{O(1)}$,
the three degrees sum to at most $2^{(96+o(1))a^3}=o(q)$.
The nonzero examples over extension fields suffice for the
Schwartz--Zippel bound~\cite{schwartz,zippel} with independent samples in $\Fq$. On the
resulting event, rank-nullity and~\eqref{eq:dimrelation} give
\[
 \dim(\cP\cap\cI)=\dim\cP-\rank\pi_{\mathsf G}
 \le\dim\cP-|\cS|-|\cH|\le\dim\cR(\mathsf G^0)\le\dim\cR .
\]
The reverse inclusion holds by definition. To check the polynomial conditions in the proof of Theorem~\ref{th:main},
test $\Delta\ne0$ and then $\rank\pi_{\mathsf G}+\dim\cR=\dim\cP$.
\end{proof}

\section{Equal sums of at most eight terms}\label{app:short}

As in Lemma~\ref{le:short}, assume throughout that $a$ is sufficiently
large. Recall that $h=a+2$, $\theta=2^{1/4}/2$ and $p,b,w$ are the floors
of $\theta h,\theta^2h,\theta^3h$, respectively. The weight of $(i,j)$
is $2^j\rho_i$, where $\rho_0=1$ and
$\rho_{i+1}/\rho_i=(1+2^h)/(1+2^{p_i})$ with $p_i=p$ for even $i$ and
$p_i=b$ for odd $i$. We convert equalities of total weight into
identities in three variables and classify those with at most six terms.

Irreducibility of $X^4-2$
over $\mathbb Q$ gives rational independence of $1,\theta,\theta^2,\theta^3$. For each fixed $c$ this yields
\begin{equation}\label{eq:sep}
 |u h+v p+t b+l w|=\Omega_c(h)
 \quad\text{if}\quad 0<\max(|u|,|v|,|t|,|l|)\le c
\end{equation}
for integer coefficients. Divide by $h$ and take the minimum absolute
limit over the finitely many choices. Rounding changes the original
sum by $O_c(1)$.

For indeterminates $X,Y,Z$, put
\[
 \mathsf R_i=\frac{(1+X)^i}
 {(1+Y)^{\lceil i/2\rceil}(1+Z)^{\lfloor i/2\rfloor}} .
\]
Substituting $(2^h,2^p,2^b)$ gives $\rho_i$. We reverse this
substitution separately on each group of terms.

\begin{lemma}\label{le:group}
If $\sum_{\nu=1}^s\epsilon_\nu 2^{j_\nu}\rho_{i_\nu}=0$ with
$s\le8$ and $\epsilon_\nu\in\{\pm1\}$, the terms admit a partition
into groups. Within each group there is an integer $j_0$ such that
\begin{equation}\label{eq:formal}
 j_\nu=j_0+u_\nu h+v_\nu p+t_\nu b+e_\nu,\qquad
 \sum_{\nu}\epsilon_\nu 2^{e_\nu}
 X^{u_\nu}Y^{v_\nu}Z^{t_\nu}\mathsf R_{i_\nu}=0
\end{equation}
as a rational function, with integer offsets $u_\nu,v_\nu,t_\nu=O(1)$
and $e_\nu=O(\log m)$. Exponents differing by
$uh+vp+tb$ with $u,v,t\in\{-1,0,1\}$ lie in the same group.
\par\nobreak\noindent\textnormal{The \hyperref[pf:group]{proof} follows below.}
\end{lemma}

For each $i$ collect equal Laurent monomials in~\eqref{eq:formal}.
Negative exponents are allowed. Count the nonzero terms separately
for each $i$. Call
\[
 (1+X)\mathsf R_i-(1+Y)\mathsf R_{i+1}=0\quad(i\text{ even}),\qquad
 (1+X)\mathsf R_i-(1+Z)\mathsf R_{i+1}=0\quad(i\text{ odd})
\]
the elementary identities. Their multiples by a nonzero rational
number and a Laurent monomial correspond to the replacements in
Lemma~\ref{le:short}. The next lemma limits how they can combine.

\begin{lemma}\label{le:classify}
Let $\sum_i\mathsf F_i\mathsf R_i=0$ with Laurent polynomials
$\mathsf F_i$ over $\mathbb Q$, not all zero, and at most six terms
in total. Either there are four terms from one multiple of an
elementary identity, or there are six from two such multiples with
one common term canceled. In the latter case the two scalar factors
have equal absolute value.
\end{lemma}
\hereproof{pf:classify}

We first translate these two lemmas back to actual degrees. The
degree cutoff matters only when a replacement uses a larger power
in an intermediate list.
\proofstart{Lemma~\ref{le:short}}{pf:short}
In a group of Lemma~\ref{le:group}, use $(i,u,v,t)$ to index a
coefficient in~\eqref{eq:formal}. When it cancels, the two sides
have equal sums of $2^j$ at that index. Merging duplicates then
gives the same power of $\fy_i$ on both sides.

\paragraph{Part (i). Lists of at most three pairs.}
If every coefficient cancels, the monomials coincide. Otherwise,
each surviving group has at least four terms by Lemma~\ref{le:classify}.
There are at most six terms in all, so just one group survives.

\emph{Six terms.}
Each surviving index occurs once. The absolute coefficients
$2^{e_\nu}$ are equal. Restoring the exponents gives two replacements
whose common pair cancels. Write them as $\mathcal A=x+y$ and
$x+y'=\mathcal B$, with $x,y,y'$ single pairs, $\mathcal A,\mathcal B$
the two lists of length two left intact by the cancellation, and addition denoting concatenation. Use
\[
 \mathcal A+y'=x+y+y'=y+\mathcal B .
\]
Both starting exponents are nonnegative since each uncanceled whole
pair contains its starting exponent. For adjacent coordinate pairs,
orient the two steps in increasing coordinate order. Both decrease
the degree. For two steps on the same coordinates the shared term
is either in the lower-degree pair or in the higher-degree pair.
In the first case the intermediate list consists of the three
lower-degree terms, so its degree is below both endpoint degrees.
In the second case it consists of $(i,j),(i,j+h),(i,j+2h)$ for
the smaller starting exponent $j$. An endpoint contains $(i,j+2h)$.
Since $d_*$ is three times a power of two,
$2^{j+2h}\le2d_*/3$, giving
$2^{j+2h}(1+2^{-h}+2^{-2h})\le d_*$.

\emph{Four terms.}
At least one surviving index occurs once, so the common absolute
coefficient is a power of two. After restoring the exponents, the
net difference at each index is a signed power of two and an integer.
Its exponent is therefore nonnegative. The four differences form
one elementary replacement.

At each index set aside the smaller of the two sums of $2^j$.
Each side uses at least two terms at its two indices of net excess,
leaving at most one term elsewhere. If any nonempty index cancels
completely, it uses this allowance on both sides and gives a single
common pair. Otherwise each side can contribute at most one pair at
the other side's excess indices. If there are two common pairs in
total, each side has exactly one term at each of its own excess
indices. The sum of a net power and a common power there must itself
be a power of two. The two powers are equal. Thus the two common
pairs duplicate one member of each side of the replacement. These
are exactly the allowed possibilities, and merging preserves degree.

\paragraph{Part (ii). Lists of four pairs.}
In $\cT_{i,j,u,v}$ the three terms at coordinates $i,i+1,k_i$
with exponents $u,v,j$ belong to one group by Lemma~\ref{le:group}.
The term with exponent $j+w$ lies in another by~\eqref{eq:sep}.
Each group needs a term on the other side since all weights are
positive. Against a list of at most three pairs, at most two remain
for the three distinct coordinates. They cannot cancel all three.
A surviving identity with at most five terms has to be elementary
by Lemma~\ref{le:classify}, but its two positive terms would have
the same coordinate.

Against another four-pair list, pairing each singleton with the
opposite triple would express $2w$ as a bounded integer combination
of $h,p,b$ up to $O(\log m)$ by~\eqref{eq:formal}, contradicting
\eqref{eq:sep}. The singletons are therefore in the same group.
With only two terms they must agree at both coordinate and exponent.
Injectivity of $i\mapsto k_i$ fixes $i$, and then $j$ is fixed.
Cancel both common terms at $k_i$. The remaining two terms on each
side have distinct coordinates, ruling out an elementary identity.
Thus they coincide, proving equality of $u,v$ as well.
\end{proof}

We now prove the partition lemma. For a nonzero rational number
write $\ordlog$ for the exponent of two in its numerator minus
that in its denominator. A sum with a unique least valuation
cannot be zero, as is seen by factoring out that power of two.
\proofstart{Lemma~\ref{le:group}}{pf:group}
For a fixed integer $c\ge1$ put
\[
 \cS_c=\{uh+vp+tb+e\mid u,v,t,e\in\mathbb Z,\quad
       \max(|u|,|v|,|t|)\le c,\quad |e|\le c\log m\}.
\]
Suppose a group has the first representation of~\eqref{eq:formal}
with these bounds. If its formal sum is nonzero, we show that its
numerical sum is nonzero and has valuation in $j_0+\cS_{f(c)}$
for some integer $f(c)$ depending only on $c$.

\paragraph{Step 1. Locate a low-degree coefficient.}
Multiply the formal sum by
$X^cY^cZ^c(1+Y)^m(1+Z)^m$ to get a nonzero polynomial $\mathsf F$.
Writing $X=(1+X)-1$ and likewise for $Y,Z$ expresses it as a
combination of at most $g=8(2c+1)^3$ products of powers of
$1+X,1+Y,1+Z$. In each variable, truncation to powers below $g$
is injective on the span of the shifted powers used. Indeed for
$s'\le g$ distinct exponents $i$, the matrix with rows
$\binom{i}{j}$ indexed by $0\le j<s'$ has nonzero determinant.
These polynomials in $i$ have degree $j$ and leading coefficient
$1/j!$, so this is a scaled Vandermonde determinant. Applying the
three injective maps in succession gives a nonzero coefficient
with each exponent below $g$.

\paragraph{Step 2. Bound the valuation.}
Assign $X^uY^vZ^t$ weight $uh+vp+tb$. Step 1 gives a nonzero
term of weight below $3gh$. All terms of weight at most $(3g+1)h$
have exponents bounded in terms of $c$ since $p,b=\Theta(h)$.
Distinct triples in this range have weights separated by
$\Omega_c(h)$ by~\eqref{eq:sep}. Their nonzero coefficients have
valuation $O_c(\log m)$ in absolute value. In the original expansion
they use only $2^{e_\nu}$ and binomial coefficients with upper index
at most $m$ and bounded lower index. Clearing a common power of two
leaves integers of size $m^{O_c(1)}$. Every remaining coefficient
has valuation at least $-c\log m$ since only $2^{e_\nu}$ contributes
denominators. Thus the least-weight nonzero term has uniquely least
valuation after substitution. Dividing out the monomial and the two
odd powers and restoring $2^{j_0}$ proves the asserted bound.

\paragraph{Step 3. Choose the groups.}
Join two terms if their exponents differ by an element of $\cS_c$.
In each connected component choose one exponent as $j_0$. A path
of at most seven edges gives the required offsets at scale $7c$.
Take $c_0=1$ and eight successive integers
$c_{j+1}>\max\{c_j,2f(7c_j)\}$. These are absolute constants.
There can be at most seven mergers, so two successive scales give
the same components. Take the smaller scale. If two components with
nonzero formal sums had equal numerical valuations, their base
exponents would be adjacent at the larger scale by Step 2. Thus
the nonzero sums have distinct valuations. The least could not
cancel, contrary to the numerical identity. All formal sums vanish.
The edges at scale one give the last assertion.
\end{proof}

The last proof uses the first and last indices to force the support
of a short relation. The two different denominator factors are needed
when the indices span at least two steps.
\proofstart{Lemma~\ref{le:classify}}{pf:classify}
Divide by the first $\mathsf R_i$ present, shift its index to zero,
and exchange $Y,Z$ if necessary so that the first step uses $Y$.
Let $k\ge1$ be the last index.

\paragraph{Case 1. Two consecutive indices.}
If $k=1$, the equation is
$\mathsf F_0(1+Y)+\mathsf F_1(1+X)=0$.
Thus $\mathsf F_0=(1+X)\mathsf G$ and
$\mathsf F_1=-(1+Y)\mathsf G$ for a Laurent polynomial $\mathsf G$.
Let $v$ count distinct pairs of $Y,Z$ exponents in $\mathsf G$
and $u$ count pairs of $X,Z$ exponents. Each nonempty group with
fixed $Y,Z$ exponents has at least two terms after multiplication
by $1+X$. Similarly $\mathsf F_1$ has at least $2u$ terms. Hence
$u+v\le3$. If $u=v=1$, then $\mathsf G$ is a single term.
Otherwise it has two terms differing in just one exponent.
For the total to be at most six, these exponents must be consecutive
and the coefficients opposite. Thus $\mathsf G$ is a term times
$1-X$ or $1-Y$. This gives two elementary identities with exactly
one term canceled.

\paragraph{Case 2. At least two steps.}
Suppose $k\ge2$. Substitution of $X=-1$ shows that $1+X$ divides
$\mathsf F_0$. Clearing denominators shows that the last denominator
factor, $1+Y$ or $1+Z$, divides $\mathsf F_k$. Thus each endpoint
has at least two terms. If all interior coefficients vanish, then
$(1+X)^k$ divides $\mathsf F_0$ and both $1+Y,1+Z$ divide
$\mathsf F_k$. The former needs at least three terms since a
binomial has only simple nonzero roots in characteristic zero.
The latter needs at least four since each nonempty row and column
of the $Y,Z$ exponent array at a fixed $X$ exponent needs two.
This exceeds six.

There is therefore an interior term. The at most three terms of
$\mathsf F_0$ share their $Y,Z$ exponents because every group at
fixed $Y,Z$ exponents has at least two terms. If $\mathsf F_1=0$,
then $(1+X)^2$ divides $\mathsf F_0$, which now has three terms.
Only one interior term remains, at an index $j\ge2$. The order at
$-1$ of $\mathsf F_0$ is at most two, by clearing negative powers
and using the binomial determinant in the proof of
Lemma~\ref{le:group} with $X=-(1+x)$. It is at least $j$ by the
identity, so $j=2$. Divide by $(1+X)^2$ and put $X=-1$.
The single term at index two would have to equal a nonzero monomial
times $(1+Y)(1+Z)$, which is impossible.

We now have $\mathsf F_1\ne0$ and
\[
 \mathsf F_1(-1,Y,Z)=-(1+Y)
 \left.\frac{\mathsf F_0}{1+X}\right|_{X=-1}.
\]
The right side is zero or has two terms, so $\mathsf F_1$ cannot
be a single term. Thus $\mathsf F_0,\mathsf F_1,\mathsf F_k$
each have exactly two terms. The root of $\mathsf F_0$ at $-1$
is simple. Dividing out the common $Y,Z$ monomial gives
$\mathsf F_0=\ff(X)$ and $\mathsf F_1=\mathsf g(X)+Y\mathsf s(X)$
where $\mathsf g,\mathsf s$ are single terms. Put $\mathsf D=\ff/(1+X)$.
Solving the identity for the last coefficient gives
\[
 \mathsf F_k=
 -\frac{(1+Y)^{\lceil k/2\rceil-1}(1+Z)^{\lfloor k/2\rfloor}}
 {(1+X)^{k-1}}\big((\mathsf D+\mathsf g)+Y(\mathsf D+\mathsf s)\big).
\]
The parenthesis is independent of $Z$. Since $\mathsf F_k$ has
two terms, the power of $1+Z$ has exactly two and the remaining
factor is a monomial times a scalar. It cannot contain a factor
$1+Y$, forcing $k=2$. Exactly one of $\mathsf D+\mathsf g$ and
$\mathsf D+\mathsf s$ is zero, so $\mathsf D$ is a single term.
The other is $1+X$ times a single term. Subtracting the first
elementary identity multiplied by $\mathsf D$ leaves the second
elementary identity times a single term. The canceled term forces
equal absolute scalars.
\end{proof}

\section{Further consequences}\label{app:extensions}

We record several consequences for representations of the signs and
for communication. Throughout, $\M$ is indexed by the $g=|\cV|$
functions before copying rows and columns. For the equations fixed in
the proof of Theorem~\ref{th:main}, copying preserves sign-rank and
$\rect$ by~\eqref{eq:copies}. Thus $\sr(\M)=\Omega(n^{3/5})$
by Corollary~\ref{co:rank} and $\rect(\M)=2^{-\Theta(a)}$.
Write $K_{\pp,\pq}$ for the fraction of points in $\cN$ where
$\pp$ and $\pq$ agree.

\paragraph{Margin complexity.}
Lemma~\ref{le:zeros}(i) supplies a uniform $\epsilon=o(1)$ such
that positive agreements are at least $1/2-\epsilon$ and negative
agreements are at most $1/4+\epsilon$. The threshold $3/8$
therefore gives a slightly sharper estimate than~\eqref{eq:margin},
\[
 \mc(\M)\le\gamma_2\left(\frac{8\K-3\J}{1-8\epsilon}\right)
 \le\frac{11}{1-8\epsilon}=11+o(1).
\]

\paragraph{The sign matrix itself.}
Recall $\D=\sum_{\bx}\alpha_{\bx}\bP_{\bx}-\J/g$ from Lemma~\ref{le:avg}.
The weights sum to one, and each $\bP_{\bx}$ has row sums one and
is supported on positive entries. For $\M=\mathbf U\mathbf V^\trans$,
Cauchy--Schwarz bounds $|\ip{\D}{\M}_{\frob}|$ by
$\|\D\|_{\op}\|\mathbf U\|_{\frob}\|\mathbf V\|_{\frob}$.
Minimizing over factorizations and writing $\eta$ for the positive
fraction gives
\[
 2g(1-\eta)=\ip{\D}{\M}_{\frob}
 \le g\norm{\D}_{\op}\gamma_2(\M).
\]
Lemmas~\ref{le:avg} and~\ref{le:sparse} give
$\|\D\|_{\op}\le 2^{-\Omega(a)}$ and $\eta=o(1)$, so
$\gamma_2(\M)\ge 2^{\Omega(a)}$. The matrix $(200\K-75\J)/23$
in~\eqref{eq:margin} realizes the same signs with bounded factorization norm.

\paragraph{Entrywise approximation.}
Fix $0<\xi<1$. Every approximation to $\M$ with maximum entrywise
error at most $\xi$ realizes its signs and has rank $\Omega(n^{3/5})$.
Some such approximation has factorization norm $O_\xi(1)$.
In each trial of Lemma~\ref{le:public}, public coins select a uniform
$\bz\in\cN$ and independently assign each field value a uniform sign.
Alice sends the sign assigned to $\pp(\bz)$. With probability $8/11$ Bob
outputs its product with the sign assigned to $\pq(\bz)$, and otherwise
he outputs $-1$. The success probability is at least
$1/2+23/550$, so a majority of $b=O_\xi(1)$ independent trials has
error at most $\xi/2$. Its expected sign differs from the target
by at most $\xi$. With coins fixed, factor the output as
the inner product of the basis vector for Alice's message and the
vector of Bob's outputs on all $2^b$ messages. The norm product is
at most $2^{b/2}$. Taking direct sums on both sides with square roots
of the coin probabilities preserves the bound. More generally, the
least rank of a $\xi$-approximation to any member of $\mathcal W_{\M}$,
minimized over the member as well, is $\sr(\M)$ by sign preservation
and the choice of a minimum-rank member.

\paragraph{Positive semidefinite factors.}
For real symmetric positive semidefinite matrices
$\mathbf A_{\pp},\mathbf B_{\pq}$ of order $k$, the score
$\tr(\mathbf A_{\pp}\mathbf B_{\pq})-\theta$ has rank at most
$k(k+1)/2+1$ for every common threshold $\theta$, by expanding in an
orthonormal basis of symmetric matrices. For Hermitian matrices the bound
is $k^2+1$. Thus either representation requires $k=\Omega(n^{3/10})$
to realize $\M$. This includes approximations to $(\J+\M)/2$ by
trace products with entrywise error below $1/2$, taking $\theta=1/2$.

\paragraph{Entrywise quotients.}
For any fixed finite sign matrix $\mathbf S$, suppose
$\mathbf B_i=\mathbf P_i\oslash\mathbf Q_i$ denotes entrywise division
with $\mathbf Q_i>0$ entrywise, $\rank\mathbf P_i\le u$ and
$\rank\mathbf Q_i\le v$. If $\mathbf B_i+\mathbf R_i\in\mathcal W_{\mathbf S}$
and $\limsup_i\gamma_2(\mathbf R_i)\le1$, then $\sr(\mathbf S)\le u+v$.
Thus $u+v=\Omega(n^{3/5})$ for the matrices in
Proposition~\ref{pr:fixedfamily}, all of which have the same margin complexity.

To prove the claim, balance the two maximum vector norms in optimal
factorizations of $\mathbf R_i$ by reciprocal scaling, using zero
vectors for a zero matrix. The span of the vectors has dimension
at most the sum of the two side sizes. Pass to a subsequence with
limiting vectors $\mathbf u_x,\mathbf v_y$ of norm at most one.
Where $S_{xy}\ip{\mathbf u_x}{\mathbf v_y}=1$, equality forces
$\mathbf u_x=S_{xy}\mathbf v_y$ with both norms one. A single linear
functional nonzero on these finitely many unit vectors gives signs
$\sigma_x,\tau_y$ with $\sigma_x\tau_y=S_{xy}$ there. Extend the signs
arbitrarily to unused indices. On these equality entries
$S_{xy}(B_i)_{xy}\ge-o(1)$. Elsewhere the signed entries are eventually
bounded below by a fixed positive constant, by finiteness. Thus for
small fixed $\lambda>0$ and large $i$, adding $\lambda\sigma_x\tau_y$
to each entry gives the required strict signs. Clearing the positive
denominators gives the realization
$\mathbf P_i+\lambda\diag(\boldsymbol\sigma)\mathbf Q_i\diag(\boldsymbol\tau)$
of rank at most $u+v$.

\paragraph{A decreasing predicate on the Boolean cube.}
The matrix $\M_n$ already depends only on the bitwise XOR of its
inputs by linearity of the encoding. For a decreasing predicate,
index $g$ bits by $\cV$ and identify a word with its support.
Choose $\bz$ uniformly in $\cN$. Mark each field value independently
with probability $1/2$. Include each $\pp$ whose value $\pp(\bz)$
is marked in a set $\cT$, independently with probability $1/2$.
For $\mathsf p(\cA)=\Pr[\cA\subseteq\cT]$ we have
\[
 \mathsf p(\varnothing)=1,\qquad
 \mathsf p(\{\pp\})=1/4,\qquad
 \mathsf p(\{\pp,\pq\})=(1+K_{\pp,\pq})/16\quad(\pp\ne\pq).
\]
Distinct functions require one or two marks and two inclusion coins.
For $|\cA|\ge3$ at least one mark and three inclusions are needed,
giving $\mathsf p(\cA)\le1/16$. On distinct pairs, $3200\mathsf p$
is at least $298$ for positives and at most $252$ for negatives
by~\eqref{eq:gap}. Thus
\[
 \ff(\cA)=\sgn(3200\mathsf p(\cA)-275),\qquad
 W_{\cA,\cB}=\ff(\cA\triangle\cB)
\]
give a decreasing sign predicate and a full XOR matrix
$\mathbf W$ containing $\M$ on the singletons. For fixed $\cT$,
the event $\cA\triangle\cB\subseteq\cT$ is equality of
$\cA\setminus\cT$ and $\cB\setminus\cT$. Its indicator is a Gram
matrix of unit vectors. Averaging and dividing the score by its gap
gives $\mc(\mathbf W)\le(3200+275)/23$. To estimate $\mathsf p(\cA\triangle\cB)$, use public coins to sample
$\cT$ and independently assign each subset of $\cV$ a uniform sign.
Alice sends the sign of $\cA\setminus\cT$ and Bob multiplies it by
the sign of $\cB\setminus\cT$. Conditional on $\cT$, the expected
product is the equality indicator. Averaging a constant number of
independent trials gives any fixed constant accuracy with probability
at least $2/3$.

\paragraph{Binary words and graphs.}
Index coordinates by all pairs $(\bz,\mathsf s)$ with $\bz\in\cN$
and $\mathsf s\colon\Fq\to\{\pm1\}$. The word for $\pp$ records
$\mathsf s(\pp(\bz))$ at each coordinate. Unequal field values receive
different signs for exactly half the choices of $\mathsf s$.
The relative Hamming distance of two words is
$(1-K_{\pp,\pq})/2$, hence at most $0.255$ or at least $0.37$.
Distinct functions give distinct words.

Join distinct vertices $\pp,\pq$ if $M_{\pp,\pq}=+1$.
Sample a constant number of independent uniform coordinates for
all vertices. The fraction of sampled bits that differ distinguishes
the two distance ranges with error at most $1/6$. To suppress loops,
give each vertex an independent uniform three-bit label and reject
equal labels. Distinct vertices get equal labels with probability $1/8$, so these
constant-bit sketches decide adjacency with error below $1/3$ on every
induced subgraph. Two disjoint sets of size at least $\xi g$
with all or none of the edges between them give $\xi^2\le\rect(\M)$.
Thus $\xi\le2^{-\Omega(a)}$.

\paragraph{Cuts in a binary tree.}
Place the $g$ functions at the leaves of any rooted full binary tree.
Follow a child with more than $2g/3$ leaves while possible, then take
the larger child. Its leaf set $\cA$ has size between $g/3$ and $2g/3$.
For any realization of $\M$, let $k$ be its rank across this cut.
By Alon et al.~\cite[Theorem~1.3]{app}, a monochromatic rectangle
occupies at least a $2^{-O(k)}$ fraction of the submatrix across this
cut. Thus
\[
 2^{-\Omega(a)}\ge\rect(\M)\ge
 \frac{|\cA||\cV\setminus\cA|}{g^2}\,2^{-O(k)}
 \ge\frac29\,2^{-O(k)}.
\]
Every tree therefore has a cut of rank $\Omega(n^{1/10})$.

\paragraph{The reverse separation.}
The order predicate on $n$-bit integers, positive when $x\le y$,
has a rank-two realization $y-x+1/2$. The protocol of Nisan and Safra~\cite{nisan}
uses $O(\log n)$ public-coin bits of communication. Viola~\cite{viola}
proved the matching lower bound for two-party comparison.
Since $\priv=\log\sr+O(1)$ by Paturi and Simon~\cite[Theorem~3]{ps},
comparison lies in $\UPP\setminus\BPP$. Corollary~\ref{co:classes}
gives a family in $\BPP\setminus\UPP$, so the classes are incomparable.

\end{appendices}
\Needspace{10\baselineskip}
\begingroup
\small
\phantomsection

\endgroup

\end{document}